\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdfauthor={Christopher D. Long},pdftitle={Geometric Origin of Tensor Factors on Smooth Quasi-Projective Varieties}}
\newcommand{\C}{\mathbb C}

\newcommand{\D}{\mathcal D}
\newcommand{\M}{\mathcal M}
\newcommand{\Oa}{\mathcal O}

\newcommand{\HH}{\mathsf H}
\newcommand{\Av}{\mathsf{Av}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Loc}{\operatorname{Loc}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\DR}{\mathrm{dR}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ind}{\operatorname{Ind}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Op}{\operatorname{Op}}
\newcommand{\bun}{\operatorname{Bun}}
\newcommand{\QC}{\operatorname{QCoh}}

\newcommand{\z}{\mathfrak z}
\newcommand{\h}{\mathfrak h}
\newcommand{\n}{\mathfrak n}
\newcommand{\g}{\mathfrak g}
\newcommand{\bo}{\boxtimes}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\reg}{\mathrm{rs}}

\newtheorem{lem}[thm]{Lemma}
\newtheorem{testlemma}[thm]{Lemma}
\newcommand{\zreg}{\mathfrak z}

\newcommand{\Rep}{\operatorname{Rep}}

\newcommand{\Lie}{\operatorname{Lie}}

\newcommand{\OO}{\mathcal O}

\newcommand{\mc}{\vartheta}
\newcommand{\gfr}{\mathfrak g}
\newcommand{\PP}{\mathcal P}

\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Der}{\operatorname{Der}}

\title{Geometric Origin of Tensor Factors\\on Smooth Quasi-Projective Varieties}
\author{Christopher D. Long}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We propose a proof that a nonzero semisimple complex local system on a smooth connected complex quasi-projective variety is of geometric origin if its determinant has finite order and its endomorphism system is of geometric origin. We allow the cohomological realization on a dense open. The argument reduces the tensor-factor question of Langer and Simpson to a moving Hecke calculation on curves with full frames at the punctures. We compare the two direct images on bounded Schubert supports. Keeping the moving vacuum center in this comparison gives individual Hecke identities at each oper parameter. The geometric-origin argument also works with the underlying comparison alone. A central-isogeny corollary supplies the complex input to one-fiber motivic lifting.
\end{abstract}

\noindent\textbf{Introduction.}\enspace\ignorespaces
A family of smooth projective varieties produces local systems by taking the cohomology of its fibers. Fiber products account for closure under tensor products. Recovering either factor is subtler. Twisting the factors by mutually inverse characters preserves their product and can destroy geometric origin in rank one. Langer and Simpson ask whether both factors are geometric when they are irreducible with trivial determinant and their product is geometric \cite[question following Proposition 2.10]{LS}.

We use \cite[Definition 2.9]{LS}. A semisimple local system is of geometric origin if, on some dense Zariski open $U$, it occurs as a subquotient of $R^if_*\C$ for a smooth projective morphism $f:Y\to U$. The family is only required over this open. Witnesses for finitely many simple factors give a single witness. Raise each cohomological degree $i$ to a common $n$ by product with $n-i$ fixed elliptic curves and K\"unneth, then use disjoint unions with repetitions.

\noindent\textbf{Main result (Corollary~\ref{ls}).}\enspace\emph{
Let $S_0$ be a nonzero semisimple complex local system on a smooth connected quasi-projective complex variety. Then $S_0$ is of geometric origin if and only if $\End S_0$ is of geometric origin and $\det S_0$ has finite order.
}

For two such systems with finite determinants, the endomorphisms of either factor split off the endomorphisms of their tensor product by normalized partial trace. The proposed criterion thus gives both factors. The projective case is considered in \cite{L}. For open curves, infinite-order unipotent monodromy survives every finite cover. This motivates retaining full frames while the Hecke point moves away from the punctures.

\paragraph{What the application needs.}
Corollary~\ref{isog} concerns a specified lift with finite central kernel. Its curve case is sufficient for the quasi-projective transfer in \cite[\S3]{ML}. The construction of a lift after passing to a cover, the arithmetic datum at one point and their compatibility are separate steps there. No part of the proof here uses that transfer.

\paragraph{Guide to the proof.}
We reduce the lifting problem to simple simply connected groups. The main comparison is \eqref{eq:3} below. Proposition~\ref{comp} compares two classical calculations on a common bounded support. Lemma~\ref{two} identifies the resulting differential direct image with the schematic one. Theorem~\ref{free} applies both to the vacuum. Theorem~\ref{extract} and Corollary~\ref{ls} give the proposed conclusion. Lemma~\ref{top} separately checks the normalization of the naive moving kernel. The classical extraction does not use this extra identification.

\paragraph{Dependencies.} We use classical geometric Satake in the ordinary IC category \cite[\S\S5.3.4--7]{BD}, \cite[\S\S4--6]{MV}, including its convolution associator and the parity convention, the critical exactness and regular equivalence of \cite{FG}, and the simply connected tensor theorem of \cite{R}. We use the classical differential-complex categories and local action of \cite[\S\S7.2--3,7.6,7.8.1--5,7.9,7.11--14]{BD}, in particular strong descent, the equivalence on the two presentations of a kernel, local convolution with the vacuum by twisted sections and the localization functor on Harish--Chandra complexes. We spell out the family Clifford action, transport and bounded-support direct image, without invoking the global conclusion of \cite[Proposition 7.14.10]{BD}. We use standard scheme and stack D-module operations as indicated below. The change of ambient space in Lemma~\ref{two} is used only on a common finite support. The additional normalization argument uses \cite[\S\S5.2,10.3,11.1]{II} only at unmarked level. No equality of enhanced sections with spectator invariants, ramified spectral action, or compatibility of a Hecke functor at an old mark is assumed.

\paragraph{Which comparison is needed.}
The extraction in Section~\ref{extraction} can be read independently of the construction of \eqref{eq:3}, taking Theorem~\ref{free} as input. Only its ordinary version on disjoint legs is needed. In particular Lemma~\ref{top} is optional. Conversely, discarding the finite-support comparison and appealing only to the abstract module assertion in \cite[7.14.10]{BD} would still require identifying the functors on the nonholonomic input $P_A$ and checking their horizontal descent. An isomorphism on each disk separately would not justify \eqref{eq:3}.

\section{The change of level}
Fix a smooth projective connected complex curve $C$ of genus $h\ge2$ and a theta characteristic $\kappa$. Put $G$ simple simply connected, $H=G^\vee$ adjoint, $\h=\operatorname{Lie}H$, $b=\dim H$, $\ell=\operatorname{rk}H$. We need the case $Z(G)\ne1$. For a nonempty finite reduced divisor $A$ define
\[
 M_A=\bun_{H,1_A},\qquad W_A=C-A,\qquad
 R_A=\Oa(\Op_{\g}^{\reg}(C,A)).
\]
Here $1_A$ means a full frame of the fiber at each mark, with no jets. All components are retained. We use Lie algebra opers, or equivalently adjoint opers, with at worst regular singularities and \emph{all} residues allowed. In Drinfeld--Sokolov coordinates, after fixing a regular projective connection, this is an affine space modeled on
\begin{equation}\label{eq:1}
 {\mathcal H}_A=\bigoplus_{i=1}^{\ell}H^0(C,K_C^{d_i}(d_i A)),
 \qquad m_A=\dim{\mathcal H}_A=(h-1)b+|A|\dim B_H,
\end{equation}
where $d_i$ are the invariant degrees and $B_H$ is a Borel. Use the usual lift of the universal oper on $W_A$ via $\kappa$ and the principal cocharacter $2\rho^\vee$ of $G$. Denote its underlying connection by $a_A$. A different central lift introduces a finite character. Regular for a vacuum oper on a disk means nonsingular.

Use the critical twist pulled back from $\bun_H$ and write $P_A=\ind^l_{\rm crit}(\Oa_{M_A})$. This is the free twisted differential module. In the ordinary left category it corresponds to induction from the inverse Pfaffian, cf.\ \cite[\S5.1.1]{BD}. The relative canonical line for adding frames is trivialized by invariant volumes since $H$ is unimodular. The twist is therefore also the half-canonical twist of $M_A$. Use the factorization gerbe for convolution throughout. A root for computing on charts need not trivialize symmetric factorization data \cite[\S1.1]{II}.

We write $\HH_V$ for interior moving convolution with the leg retained, normalized as an ordinary left connection there. Write $\mathcal V(a)$ for the associated flat coefficient. We first use the classical IC action of \cite[\S\S5.2,7.8]{BD} in the ordinary realization. For the naive convention of \cite[\S\S1.7,5.2]{II} see Lemma~\ref{top}. We index by the orbit on the output-framed Grassmannian. If the orbit of $\mu$ is labeled by $-w_0\mu$, transport both the pinned oper identification and the representation by opposition. This keeps the associated bundle unchanged, including its central character.

\paragraph{Logical structure.}
We first construct the commuting operators and show
\begin{equation}\label{eq:2}
                  P_A\otimes^L_{R_A}k(z)\ne0
                \qquad(z\in(\Spec R_A)(\C)).
\end{equation}
The comparison to check is the free formula
\begin{equation}\label{eq:3}
 \HH_V(P_A)\ \simeq\ P_A\otimes_{R_A}\mathcal V(a_A)
                         \qquad\text{over }M_A\times W_A.
\end{equation}
The right side is an external tensor over the coefficients. The main implication runs from Lemmas~\ref{family}, \ref{recon} and \ref{transport} through Proposition~\ref{comp} and Theorem~\ref{free} to Theorem~\ref{extract} and Corollary~\ref{ls}. The proof of \eqref{eq:2} makes no use of \eqref{eq:3}. The additional compatibility with the original right action gives the individual specialized Hecke identities for \eqref{eq:2}. We isolate its proof at the end of Section~\ref{theta}. In the application, plain simultaneous formulas on disjoint points already suffice, with equivariance for frame translations and permutation of the adjoint legs. No compatibility at a stationary mark with a ramified Satake functor is used.

\section{The differential operators at full level}
The stacks $M_A$ are very good. Indeed $\bun_H$ is very good in this genus \cite[\S2.1]{BD}, and the map adding frames is smooth and representable. The locus with stabilizer dimension at least $j>0$ lies over the corresponding locus downstairs, of codimension greater than $j$. In particular the order filtration of the sheaf of twisted operators has associated graded the functions on the classical cotangent cone. In a smooth atlas the equations for that cone are the zero moment equations of the relative tangent directions. They have expected codimension, and no component is confined to positive stabilizer dimension. This is the good-stack calculation of \cite[\S1.1]{BD}. Left induction of a vector bundle is in a single normalized degree by the same filtered Koszul resolution.

\begin{prop}[A pole bound for the global vacuum]\label{ward}
The interior vacuum-center action on $P_A$ factors through a homomorphism
$R_A\longrightarrow\End(P_A)$ invariant under change of the old frames. With the generators of \eqref{eq:1} given weights $d_i$, its symbol map is the Hitchin map with simple poles at $A$, up to the standard graded identification of invariant generators.
\end{prop}
\begin{proof}
On $W_A$ use the horizontal map of \cite[\S2.8.6]{BD} from the vacuum center $\z_{W_A}$ to global twisted operators with coefficients in $\Oa_{W_A}$. On the left free module global operators act on the right, reversing their order of composition. The subalgebra in question is commutative. At a point this is the invariant vacuum-vector construction, using the lifted infinitesimal action on the torsor of formal frames. At distinct points the actions commute by simultaneous gluing, and commute also with changes of the stationary frames. Horizontality identifies the higher Taylor coefficients with derivatives. We prove the bound directly, without invoking the unproved equality (128) in \cite[\S3.8.2]{BD}.

Let $s\in A$, let $u$ be an étale parameter centered at $s$, $y$ its value on the moving graph and $v=u-y$. Work locally at $y=0$. Use the smooth group scheme $\mathcal J$ obtained by dilating $H_C$ to the identity at $A$. A $\mathcal J$-bundle is an $H$-bundle with these frames, as seen by taking frame-compatible transition functions. On the formal disk of the moving graph its Lie lattice, over the local coefficient ring $D$ in $y$, is
\[
 (v+y)\h\otimes D[[v]]\subset\h\otimes D[[v]].
\]
A meromorphic $\mathcal J$-current can have powers of $v$ inverted in this lattice. The torsor of $\mathcal J$-trivializations on the disk is pro-smooth and faithfully flat by lifting through successive jets. The morphism $\mathcal J\to H_C$ maps this torsor to the ordinary moving frame space over the unmarked stack.

A current acts infinitesimally by changing the gluing on the punctured disk over the dual numbers, leaving the trivialization on the new disk. This construction is compatible with forgetting the old levels. Pull the critical line action back along the resulting map of frame spaces, using the induced map of the loop Lie algebras. This gives the pullback central extension with cocycle a multiple of $\Res_v (dX,Y)$, split on positive modes, cf.\ \cite[\S\S4.4.12--16]{BD}. In particular all the following lifts use the coordinate splitting on nonpositive Laurent polynomials. It agrees with the positive splitting on constants. The cocycle is zero on this subalgebra.

For $k\ge1$, $X\in\h$, put $c_k=(-1)^k$ and
\[
                  j_k(X)=X(y^k v^{-k}-c_k).
\]
This current extends in the meromorphic $\mathcal J$-lattice because $y^k-c_kv^k$ is divisible by $v+y$. Over $y\ne0$ replace each $y^kX[-k]$ by $j_k(X)+c_kX[0]$ in a vacuum monomial. Commute the constant modes to the right, using
$[X[0],j_k(Y)]=j_k([X,Y])$.
They kill the inducing vector. Every surviving term is a product of extending currents. No constant mode by itself needs to act at the special point.

Perform this calculation in the relative transfer module for the projection of the frame torsor to $M_A$ with $y$ retained. In local line frames the module is the pullback of twisted operators on the base in the bundle directions. The rightmost vertical vector fields annihilate the transfer generator. Changing the local line frame conjugates the calculation. A finite word uses only finite jets when applied to this generator. Indeed changing a frame modulo $v^N$ affects its derivative by a current of pole order $k$ only modulo $v^{N-k}$. For $\mathcal J$ use the basis $(v+y)X$, in which brackets have regular structure coefficients. The scalar cocycle involves only finitely many jets as well. This gives regular pullbacks of the scaled operators. For a central state the two pullbacks on the torsor self-product agree off $y=0$, hence everywhere by $y$-torsion freeness of the pulled-back constant family of operators. Faithfully flat descent gives the claimed extension. This avoids testing stack differential operators just on global functions.

A basic Feigin--Frenkel state of conformal weight $d_i$ is a finite sum of vacuum words with $\sum k=d_i$, and its order-$d_i$ part is the basic invariant in the $[-1]$ modes. Here we use the graded Feigin--Frenkel description \cite[\S\S3.1,3.7]{BD}, \cite[\S5.1]{II}. Triangular homogeneous changes allow products of smaller generators and derivatives, of the same total weight. Such operations preserve the pole bound. A reference projective connection changes the expressions by regular lower terms. We have proved a pole bound $d_i$ for the value field, and differentiation gives the corresponding jet bounds.

Interpolate each field by sufficiently many evaluations in $W_A$. This produces a finite set of mutually commuting operators giving the global coefficients in \eqref{eq:1}. Check on quasi-compact opens using sections of the fixed order sheaf tensored with sections on the curve. The interpolation is independent of the open and glues. Horizontality then gives the asserted factorization for the whole center. Finally a current $X[-1]$ pairs with a Higgs field at an interior point by residue, giving evaluation against $X$. Hence the leading symbols are the invariant polynomials of that Higgs field there. Interpolation proves the symbol assertion. A sign from the right-action convention amounts to replacing the Higgs field by its negative.
\end{proof}

\subsection{Nonvanishing for every oper parameter}
\begin{thm}[Nonvanishing at full frame level]\label{nonv}
For every $A$ and $z$ as above, the derived specialization \eqref{eq:2} is locally coherent, nonzero, and concentrated in normalized degree zero. This holds on each component. In particular it holds for nonregular nilpotent boundary monodromy and for apparent singularities.
\end{thm}
\begin{proof}
Write $a=|A|$, $r=\dim H/B_H=(b-\ell)/2$ and $p=\dim M_A=(h-1)b+ab$. First consider $F=\bun_{H,B_H(A)}$, the stack with one flag at each mark. Its cotangent vectors are Higgs fields with simple poles and residues in the respective nilradicals, by Serre duality. We recall the conormal argument giving dimension at most $\dim F=(h-1)b+ar$ for its globally nilpotent cone. Compare \cite{BKS}.

For a generically nilpotent field, take a second rational Borel reduction containing the field in its nilradical. The generic bundle is split over $\C(C)$ by Steinberg's theorem \cite[Theorem 1.9]{St}, since this is a perfect field of cohomological dimension one by Tsen's theorem \cite{Tsen}. For a nonzero nilpotent $e$, one can even work with a Jacobson--Morozov triple over the algebraic closure. Its descending weight filtration on the adjoint representation is defined over the original field. Indeed it is the centered filtration for $\operatorname{ad}e$ raising weights by two, uniquely characterized by the isomorphisms from weight $-j$ to $j$ by the $j$th power for $j\ge0$, as seen on each irreducible $\mathfrak{sl}_2$ string. Uniqueness gives Galois invariance. Its stabilizer in $H$ is the nonnegative-weight parabolic, by the cocharacter criterion in the faithful adjoint representation. Hence that parabolic is rational, and $e$ lies in its nilradical. Refine it to a rational Borel, possible since the group is split and rational parabolics are conjugate to standard ones. For zero any Borel suffices. The reduction extends over the curve by properness. Stratify the stack adding this reduction by its degree and its relative positions to the old flags. It is covered by countably many finite type pieces over any finite type chart, by the schemes of sections of the flag bundle.

For a fixed stratum the Higgs covector annihilates its tangent image. Indeed the infinitesimal changes are represented by cocycles in the sheaf of sections of the second Borel algebra taking values in the intersection of the two Borels' algebras at the marks. Locally one can fix both flags at the mark because their relative position is fixed, and then lift a framing of the second reduction off the mark. Pairing with the field vanishes generically on this sheaf and hence as a map to $K_C$. On a smooth atlas $D\to F$ the pulled-back covectors therefore lie in the conormals of the maps of these pieces to $D$. Stratify each reduced source into smooth varieties mapping submersively onto smooth locally closed subvarieties of $D$, by generic smoothness and induction. Each resulting conormal has dimension $\dim D$. A complex irreducible variety is not covered by countably many closed subsets of smaller dimension. Applying this on the atlas, and subtracting its relative dimension, gives the bound.

On $M_A$ the cotangent fields have arbitrary simple residues. If all Hitchin symbols vanish, every residue is nilpotent by its leading invariants. Choose flags with these residues in their nilradicals. Thus the zero fiber is covered set-theoretically by the preceding nilpotent cone with \emph{independent} full frames added at $A$. Its dimension is at most
\begin{equation}\label{eq:4}
                 (h-1)b+ar+ab=2p-m_A.
\end{equation}
This counts the frames without imposing compatibility with the auxiliary flags. Counting only compatible frames here would give an erroneous smaller dimension.

On a smooth chart the cotangent cone is Cohen--Macaulay of pure dimension $2p$ plus the relative dimension of the chart, by goodness. The $m_A$ symbols cut it in the expected codimension by \eqref{eq:4} and the height theorem, hence are a regular sequence locally along the zero fiber. Elsewhere their Koszul complex is acyclic. Give the ordinary Koszul complex on the commuting operators minus $z$ the shifts in order filtration prescribed by $d_i$. Its graded complex is the symbol Koszul complex. The order filtration is exhaustive, bounded below on each term and the complex has finite length. Lifting leading terms degree by degree downwards proves exactness outside degree zero and identifies the associated graded of the quotient with the structure sheaf of the zero fiber, up to the induction line. The zero section is present on every component. This proves \eqref{eq:2}, including nonvanishing, without reducedness of the fiber or properness of the Hitchin map.
\end{proof}

\paragraph{Comparison with smaller levels.}
At maximal unipotent level the residues are in $\n^\perp=\mathfrak b_H$. Vanishing of their invariants forces their Cartan projections to vanish. The nilpotent cone there is therefore set-theoretically the pullback of the flag nilpotent cone by the torus torsor. Its dimension is at most $(h-1)b+a(r+\ell)=m_A$, the dimension of that bundle stack. The same symbol proof applies, using $\mathcal J$ dilated to the maximal unipotent group (the currents $j_k$ still lie in its lattice). We use full frames below because they also trivialize evaluation at the stationary marks. We do not infer nonvanishing after an arbitrary further character projection.
\section{The change of variables as a chain map}\label{chain}
The proof in \cite[\S7.8.8]{BD}, referred to in \S7.14.10, displays a graded transport by $\Ad_g$ and by the lifted line. Read as a pointwise formula with no action on the differential-form factors, this does not suffice. Take $\mathcal G=\mathbb G_a$, $\mathcal K=1$, $\PP=\mathbb A^1$, translations, and trivial input and twist. The Chevalley model is the ordinary de Rham complex up to the common shift. Under $(s,x)\mapsto(s,y=x+s)$ one has $dy=dx+ds$. A map sending $y$ to $x+s$ and $dy$ to $dx$ fails on the differential of $y$. This is a test of the literal formula, not a counterexample to the theorem. We describe explicitly the extra transport needed for complexes over the de Rham algebra.

\subsection{Frames and lattices}
Let $Y$ be the ordered disjoint locus for a nonempty list of disks over $W_A$. Work first on the coordinate torsor with the lift supplied by $\kappa$. Write $\mathcal G=\prod LH$, $\mathcal K=\prod L^+H$, $\gfr=\Lie\mathcal G$ (a local notation, distinct from the spectral Lie algebra). Write $\PP$ for the space of formal trivializations at these disks over $M_A\times Y$. The action is by changing the gluing, retaining the old frames through the isomorphism away from the disks. In particular $\mathcal K\backslash\PP=M_A\times Y$ in relative coordinates. All arguments with the moving frames also work without old frames. Put $K_j=\ker(\mathcal K\to\prod H(\C[v]/v^j))$ and $\mathfrak k_j=\Lie K_j$, with separate variables understood.

The finiteness requirement of \cite[\S7.11.18]{BD} is local on bounded opens. For example, for a faithful linear representation twist its bundle sufficiently positively on such an open so that it is generated and has no first cohomology. Boundedness allows this uniformly. A nonzero section has at most the degree of the bundle as its vanishing order, by saturation and global generation of the quotient. Taking longer jets at one moving point injects global sections into a fixed jet bundle. The Grassmannian of their images, the evaluation Quot parameter and the jet compatibility conditions then give the usual framed scheme. Reductions to $H$ are sections of the associated affine quotient, obtained by embedding it equivariantly into a vector space and imposing the defining equations on sections. A reduction with specified induced frame amounts to the additional condition that the frame on the finite disk lie in the reduction there, a closed condition in the affine quotient description. This gives representability. Smoothness is a separate issue. A reduction map to the stack of vector bundles need not be smooth. Instead the obstruction for the $H$-bundle with frames on the finite divisor $D$ lies in $H^2(C,\operatorname{ad}(\mathcal P)(-D))=0$. Indeed lift the framed transition functions locally through a square-zero extension, using smoothness of $H$ and affineness of the overlaps. The failure of the cocycle is a 2-cocycle with coefficients in this sheaf tensored with the square-zero ideal. Vanishing allows a correction. This works relative to the moving sections, with $D$ including the old marks. Infinitesimal stabilizers vanish at sufficiently deep level by the same jet injection, since an automorphism preserving the jets fixes all sections of the generated twist and hence the bundle. The higher congruence kernels act freely with smooth quotients. The proof only uses such charts locally.

On the full output frame space write $\Lambda$ for the pullback of the \emph{global} Pfaffian line. In the central extension convention of \cite[\S4.4.12]{BD} its weight is $+1$. The line in the localization complex is
\[
               B=\Lambda^{-1},\qquad \text{central weight }-1 .
\]
The local input has weight $+1$. On the Grassmannian the \emph{local} Pfaffian $\lambda_{\rm loc}$ has weight $-1$ by \cite[\S4.6.4--5]{BD}. The twist of the right intersection module for taking sections is $\lambda_{\rm loc}^{-1}$. These duals have different reasons. In ordinary left differential induction the conversion is
\[
 D\otimes_{\OO}\Lambda^{-1}
   \simeq\Lambda^{-1}\otimes_{\OO}D_\Lambda,\qquad
 D_\Lambda=\Lambda\otimes_{\OO}D\otimes_{\OO}\Lambda^{-1}.
\]
The right $\OO$-structure on $D$ matters. In reading \cite[(382)]{BD}, the line in the left tensor factor $D\otimes B$ must be dual to the line defining the twisted operator ring on the right. Taking the same symbol literally for both lines gives incompatible tensor factors. The displayed convention also recovers \cite[\S5.1.1, (283)]{BD}. We first work in this ordinary realization and then tensor back by $\Lambda$, transporting the Hecke kernels by that equivalence.

\begin{lem}[Family Clifford lift]\label{family}
The graded geometric module of \cite[\S7.14.3]{BD} has a genuine action over arbitrary coefficient algebras, compatible with the adjoint action on the Clifford generators. Its infinitesimal action on any local section is continuous for the congruence topology.
\end{lem}
\begin{proof}
All differentials in this proof are relative to the coefficient algebra $R$. For $g\in\mathcal G(R)$ work locally with bounded poles for $g,g^{-1}$ in a closed faithful realization. Choose $m$ so deep that $Q=gK_m g^{-1}\subset K_1$, then $b$ with $K_b\subset Q$. Matrix multiplication proves both inclusions scheme-theoretically, also after arbitrary base change. Increase indices as needed for free charts at source and target. The quotient by $Q$ is the translate of the quotient by $K_m$. Here is a check on the intervening change of finite jet levels. Choose $r\ge m$ with $gK_rg^{-1}\subset K_b$. Inside $\mathfrak k_m/\mathfrak k_r$ the submodule
$\Ad_{g^{-1}}\mathfrak k_b/\mathfrak k_r$ is split by conjugating the Laurent projection onto $\mathfrak k_b$. This retraction fixes $\mathfrak k_r$ and so descends. It is an ideal by normality of $K_b$ in $\mathcal K$. Log and exponential on positive jets identify the quotient group with the finite locally free quotient Lie module with its nilpotent Campbell--Hausdorff law. Indeed the log on positive jets of $H$ is the formal group log in characteristic zero and conjugation commutes with it. Thus $Q/K_b$ is smooth and the map of frame quotients is its torsor. In particular no assertion of flatness about an intersection of incomparable lattices is required.

Use generators $i_x$ of degree $-1$ and dual generators of degree $1$ with anticommutator evaluation. Write $\lambda_L$ for the simultaneous kernel of $L$ and its continuous annihilator. With $\mathfrak q=\Lie Q$ the two transitions are
\[
\begin{aligned}
\lambda_{\mathfrak q}&=\det(\mathfrak q/\mathfrak k_b)\otimes\lambda_{\mathfrak k_b},\\
\omega(Q\backslash\PP)&=\det(\mathfrak q/\mathfrak k_b)\otimes\omega(K_b\backslash\PP).
\end{aligned}
\]
Lines are pulled to the frames, the determinant sits in negative rank and canonical forms in dimension. The first map from right to left multiplies by a top exterior word, the second contracts top forms with vertical vectors in the same determinant convention. Equivalently use the determinant of the relative cotangent sequence with graded interchange. These identifications compose for a flag by ordering the successive quotient blocks in the exterior word. The finite Clifford calculation is valid over $R$: use the exterior algebra of a split finite block, whose creation and deletion operators generate its matrix algebra by the occupation projectors. Every vector of the discrete module uses a finite block relative to the reference vacuum, and a change of lattice is computed between common Laurent bounds. These matrix identifications extend by adding the unchanged tail. This proves the vacuum-line equivalence on the required families.

Normalize $\lambda_{\mathfrak k_m}$ by $\omega(K_m\backslash\PP)$. Translation of the quotients identifies this with the required line at $\mathfrak q$, by transport of relative top forms. It extends uniquely to an intertwiner for $\Ad_g$ and its inverse dual. The relative tangent sequences commute with translations for nested subgroups. Passing to a deeper common subgroup therefore preserves the intertwiner, and for two translations use a level sufficiently deep for both successive images and their composite. The maps on top forms then compose literally. This proves the group law with no projective scalar. All maps just used respect scalar extension. Deep positive elements fix a given finite-level vacuum generator by normality and triviality on its quotient. They fix each finite Clifford word on that generator at sufficiently deep level, since the commutator with each vector enters the annihilating tail and the dual action has the analogous property. This proves continuity, also for coefficients pulled from a finite level. The same argument applies to $B$ with the positive splitting.
\end{proof}

\subsection{The differential on the discrete module}
Let $\mathcal A$ be the bi-equivariant kernel complex on $\mathcal G$ and $M$ an ordinary Harish-Chandra module of central weight $+1$. The product vacuum is of this kind. Write $C_{\PP}(M)$ for the relative localization complex, with Clifford factor, $B$ and $M$. Use unshifted formulas and apply the same quotient shift to both sides. For $a\in\gfr$, let $\rho_a$ denote the infinitesimal representation on sections, with geometric term induced by inverse translation on the argument and algebraic term on $M$. Put $L_a=-\rho_a$. Write $i_a$ for contraction in the convention of the point field $x\mapsto\exp(ta)x$, the negative of contraction for the inverse field. The Cartan relations in this convention are
\[
 [d,i_a]=L_a,\quad [L_a,i_b]=-i_{[a,b]},\quad [i_a,i_b]=0 .
\]
Brackets are graded. The sign is forced by the antihomomorphism from the Lie algebra to point fields of a left action. The central weights cancel in $\rho$. Products of forms on $\mathcal G$ and operators on the second factor use the graded tensor rule.

\begin{lem}[Cartan reconstruction]\label{recon}
For ordinary discrete $M$ the first Cartan identity determines a unique differential. It has order at most one. The construction commutes with parameter extension and transport of the data.
\end{lem}
\begin{proof}
The last two identities and $[L_a,L_b]=-L_{[a,b]}$ already follow from the action and the chosen signs. Use a Laurent basis, a homogeneous lattice generator and the associated semi-infinite exterior basis. A state $v$ with arbitrary coefficient has occupied set $I$ differing in finitely many entries from the positive modes. Creation $i_a$ kills it precisely on occupied modes for nonzero coefficient. Dual deletion is denoted $\epsilon_a$. Relative degree decreases by one on adding an entry. All claims are local and additive in coefficients.

For $a,b\in I$ one has $i_aL_a v=0$ and $i_bL_a v+i_aL_b v=0$. In each state $J'$ one degree higher define the component of $dv$ by
\[
                   (dv)_{J'}=(\epsilon_a L_a v)_{J'},\qquad a\in I\setminus J'.
\]
There is such an $a$ by relative degree. For two choices applying $i_b i_a$ to the proposed component gives the same result by the preceding relations and the exterior signs, and is injective on that state. Only finitely many occupied $a$ have $L_a v\ne0$ by continuity, so this is a finite sum locally. Since $L_a v$ contains $a$ for occupied $a$, it gives $i_a dv=L_a v$ for these $a$.

Put $R_c=[d,i_c]-L_c$. The identities imply $[R_c,i_a]+[R_a,i_c]=0$. For $c$ unoccupied, $R_c v$ is therefore killed by every occupied $i_a$ (also $R_a i_cv=0$), and by $i_c$ itself. This would require a state containing $I\cup\{c\}$ in the original degree, which is impossible. Continuity extends the relations to series, since both $v$ and $dv$ have annihilating tails.

Any positive-degree operator supercommuting with all creations is zero by the same occupied-set test. This proves uniqueness, then $[d,L_a]=0$ by Jacobi against each creation, then $d^2=0$ in the same way. For a function $f$, $[d,f]$ and multiplication by the anchor pullback of $df$ have the same anticommutators with every creation, hence coincide. These generate the Leibniz rule for forms. Uniqueness glues the construction and proves covariance, using relative operators throughout. This proves the case of \cite[\S7.14.5]{BD} used here. In particular we do not extend the occupied-set uniqueness argument to arbitrary graded coefficients.
\end{proof}

Write $s(g,x)=(g,gx)=(g,y)$. On the output side take the complex with coefficients $B_y$, the Clifford module at $y$, and the local coefficient of \cite[\S7.8.2]{BD} on the group. The latter is the line of lifts tensored with $M$, with connection in the group variable $d+\rho_M(\widehat\mc)$ in a lift $\hat g$, where $\widehat\mc=\hat g^{-1}d\hat g$. The affine action on $M$ at $y$ is transported by $\Ad_{\hat g^{-1}}$: an output displacement $\exp(ta)g$ has left logarithmic derivative $\Ad_{g^{-1}}a$. This also fixes the direction of the action in any translation convention.

Let $U$ denote pullback by $s$ with fixed-$g$ transport back on the Clifford factor and inverse-lift transport $B_{gx}\to B_x$. It leaves $M$ in the input frame. If $\hat g$ is multiplied by $c$, inverse transport on $B$ is multiplied by $c$, exactly the change of the frame in the line of lifts. Thus $U$ pairs that line with $B_{gx}$ independently of the lift used to express a section. Put
\[
 \mc=g^{-1}dg,\qquad J=\sum_a\mc^a i_a,\qquad
                       \Phi=\exp(J)U .
\]
This is the direction from output coordinates to input coordinates. The reverse transformation uses $U^{-1}\exp(-J)$. It is a version of the contraction exponential in the Weil and Cartan models \cite[\S4.1]{AM}.

\begin{lem}[Transport]\label{transport}
On the full action space $\Phi$ is an isomorphism of the relative differential complexes over the output. It intertwines the two frame actions, with contractions, and the simultaneous coordinate action.
\end{lem}
\begin{proof}
Write $D=d_{\mathcal A}+d_{C_{\PP}(M)}$ on the input side. The Cartan relations give
\[
 [D,J]=i_{d\mc}-\mc^a L_a,\qquad
 [[D,J],J]= i_{[\mc,\mc]},\qquad [[[D,J],J],J]=0 .
\]
Repeated indices are summed. In the middle equality the two odd coefficients anticommute and $[L_a,i_b]=-i_{[a,b]}$. Hence the Maurer--Cartan equation gives
\begin{equation}\label{cartan}
             e^{-J}D e^J=D-\mc^a L_a=D+\rho(\mc).
\end{equation}
For fixed $g$ the differential on the Clifford factor transports by $U$ to the input differential. This follows from the Cartan characterization \cite[\S\S7.13.27,7.14.5]{BD}, since the transported affine action on $M$ is the one specified above. Differentiating $U$ with $g$ variable gives the extra term $-\rho_{\rm geom}(\widehat\mc)U$ in $DU$, where the geometric representation includes the Clifford and $B$ factors. Indeed for $g\exp(ta)$ the pullback is the further inverse transport by $\exp(ta)$. The calculation is local in a lift. Splitting $\rho(\mc)$ in \eqref{cartan} into geometric and input actions cancels this extra term and leaves $+\rho_M(\widehat\mc)$, precisely the coefficient connection on the output side. The central parts change oppositely under replacement of the lift. This proves $D\Phi=\Phi D_{\rm out}$.

For a one-form $\beta$ on the output space $\PP$, conjugation of its fixed-$g$ pullback by $e^J$ adds contraction with the point field of $\mc$. This follows from $[i_a,\beta\wedge]=\beta(a_{\PP})$ and the second commutator vanishes. This is exactly the differential of $(g,x)\mapsto gx$. Thus $\Phi$ is linear for forms pulled from the output, as required for the direct image.

For the right action on input coordinates use $(g,x)\mapsto(gk^{-1},kx)$. If $r_a$ is its group-direction field, then $\mc(r_a)=-a$. For left translation $g\mapsto kg$ the field $\ell_a$ has $\mc(\ell_a)=\Ad_{g^{-1}}a$. Conjugating the two input contractions gives
\[
 \begin{split}
 e^{-J}(i^{\mathcal A}_{r_a}+i_a)e^J&=i^{\mathcal A}_{r_a},\\
 e^{-J}i^{\mathcal A}_{\ell_a}e^J
   &=i^{\mathcal A}_{\ell_a}+i_{\Ad_{g^{-1}}a}.
 \end{split}
\]
In the second line $U$ identifies the extra term with contraction on the output frame. These are the right descent and residual left contractions of the local action. There are no input homotopy operators for an ordinary $M$. The group equalities follow from multiplication of lifts, the splitting over $\mathcal K$, and the transformation of $\mc$ by constant left and right translations. In particular the comparison is made before taking basic objects.

Every coordinate automorphism acts on $\mc$ through the induced Lie algebra map and on contraction by the same transport. Their pairing is invariant. The same calculation works over dual numbers for infinitesimal translations: substitution $v\mapsto v-\epsilon$ preserves the full positive lattice and residue and transports multiplication and the lifted action. Thus the maps intertwine $\Der\C[[v]]$ as well as origin-preserving changes and their theta lifts. The differential used for $\mc$ is relative in the group direction. Parameter derivatives act on the whole formula by the coordinate action of \cite[\S7.9]{BD}. The actions for separate disks commute. Infinitesimal displacements compose by addition, and formal changes by substitution, so the same maps work on the infinitesimal groupoid. No fixed jet quotient is translated as if it were stable.
\end{proof}

\paragraph{Why the exponential makes sense.}
For a finite family of bounded loops and their inverses, the entries of $g^{-1}dg$ have a common lower Laurent bound, as is seen after a faithful linear embedding. For the kernel use its $\Omega^!$ presentation \cite[\S7.11.12]{BD}. On a section carried by a reasonable stage, one-forms act through their restriction to that stage, including its nilpotents. A section of the discrete Clifford module is killed by contractions from a sufficiently deep positive lattice. This follows first for a lattice vacuum, then for finite Clifford words by continuity. It holds locally uniformly on any finite collection of sections. Anticommutation ensures that the same lattice kills all further contraction words. Thus $J$ factors on the section through a finite-dimensional Laurent window and every term past the dimension of the window vanishes. These bounds depend on the section. Differentiating or transporting a finite expression can require a larger window. Compute in a common enlargement before using \eqref{cartan}, never by making a finite window into a Lie algebra quotient.

\paragraph{First principal parts and composition.}
There are two differential calculations here. In Lemma~\ref{family} take relative top forms over the entire parameter algebra, then differentiate the resulting action \emph{as a map} over the group. Over the first principal parts of each supporting stage the two universal loops satisfy $g_2=g_1(1+\mc)$ with square-zero increment, and similarly for the lift. Applying the proved group law to inverse transport gives $1-\rho_{\rm geom}(\widehat\mc)$ on the pulled-back finite expression, including the derivative on its determinant line. This works for universal differentials on nonreduced stages, where testing tangent vectors at closed points would be insufficient. The identity $d(g^{-1})=-g^{-1}(dg)g^{-1}$ proves the Maurer--Cartan relation there. A change of lift adds $d\log c$ centrally, canceled by the opposite weight. For successive transports, fixed transport through $h$ conjugates the contraction for $g$ to that for $\Ad_{h^{-1}}\mc_g$. The two contraction exponentials commute in the graded tensor product. Their product is the exponential for $\mc_{gh}=\Ad_{h^{-1}}\mc_g+\mc_h$. This proves the strict cocycle, also along a variable frame change. All statements are relative in the disk coordinates before passing to the parameter connection.

\section{Relative direct image with full frames}\label{derived}
\begin{prop}[Restricted Hecke comparison]\label{comp}
Take the ordinary input $M=\mathbb V_I$ (the product vacuum) and a product of disjoint classical spherical IC kernels $\mathcal A$ with bounded Schubert support. In the classical formalism of Sections~1 and 3, using the strict transport of Lemma~\ref{transport}, there is an isomorphism
\[
            \HH_{\mathcal A}\Delta(M)\simeq\Delta(\mathcal A\star M)
\]
with the leg connection. In this formula $\Delta$ denotes derived localization.
\end{prop}

\paragraph{Precise input to the comparison.}
The kernel in Proposition~\ref{comp} is in the classical category of \cite[\S\S7.9.2--5, 7.11.17]{BD}. Include its two strong arc actions, the weak coordinate action with infinitesimal translations, and the chosen theta lift. In this paper take exterior products of the ordinary spherical IC objects, with finite sums allowed. On the right quotient use the de Rham representative (353) of \cite[\S7.11.13]{BD} for the right intersection module. The positive group acts strongly by \cite[\S5.3.4]{BD}. In the right de Rham chains the contraction for a field is exterior insertion of that field, with the point-field sign. The commutator with the chain differential is the action on the coefficient and the bracket action on the exterior factors. This follows by separating the terms hitting the inserted field in the Chevalley differential. Equivalently use precomposition on (353) by the contraction on forms, with the graded Hom sign. These formulas are continuous: a finite stage and an order bound suffice on each section, and insertion can be tested on finite words. They give the strong structure before the incidence replacement. The action on the ordinary kernel uses no theta character. On the left quotient transport by inversion. We use the equivalence of these presentations in \cite[\S7.11.17]{BD}. Proposition~\ref{comp} is an identity in this classical setting. Its use on a finite-type stack will be justified independently in Section~\ref{ambient}.

\paragraph{The issue.}
Three steps require proof. A quasi-isomorphism of complexes of vector spaces need not survive differential induction \cite[\S7.2.6]{BD}. A termwise acyclic representative of the kernel need not a priori remain so on the correspondence. Finally, a section of a frame torsor need not preserve the connection or even be smooth. We give a direct-image calculation that uses only smooth finite-dimensional \emph{output} charts for the derived tests. We prove the projection case required from \cite[\S7.11.16]{BD}, whose verification is left to the reader there. No assertion about a derived inverse image under an infinite frame section enters the proof.

\paragraph{Two descent checks.}
We first calculate on a frame torsor, where there is an actual map of complexes. We descend that map with its group differentials in Section~\ref{matching}. We then compare two smooth presentations of a finite support in Section~\ref{ambient}. In this second step we descend maps on the integrand in the heart, before applying the proper projection. These are different assertions. Isomorphisms between the cohomologies of the outputs on separate charts would not suffice for the first one.

\subsection{The projection test}\label{proj}
Let $X=\mathcal G/\mathcal K$. Write $Z\subset X$ for a finite union of bounded Schubert supports, enlarging to a stable closed union as needed. Write $\widehat X$ for the formal neighborhood of $Z$. Consider
\[
 q:\widehat X\times U\longrightarrow U
\]
for $U$ smooth affine of finite type. We use absolute differential complexes first. A dot denotes the underived direct image, and $D_L F$ on a space $L$ means the right differential complex with terms $\operatorname{Diff}(\OO_L,F^j)$ and differential $P\mapsto d_F\circ P$. A $D$-equivalence means an isomorphism on cohomology after this operation. On a smooth scheme these terms are $F^j\otimes_{\OO_L}\D_L$. The complexes are over $\Omega^\bullet$, with the discrete $\Omega^!$ convention on ind-schemes \cite[\S\S7.2.1--7,7.11.4,7.11.7--13]{BD}. All totalizations below use direct sums.

\paragraph{Support.}
One may calculate on the formal neighborhood. On an affine open of a finite stage, a section supported on $Z$ is killed by $I^b$ for some $b$, where $I$ cuts out the reduced support. Then $I^{b+1}$ and $d(I^{b+1})$ annihilate the section. This puts it in the stage defined by the corresponding quotient of \emph{forms}. The power can depend on the section. A differential operator of order $r$ into coefficients killed by $I^b$ kills $I^{b+r}$ by iterated commutation. Its local image is contained in such coefficients after increasing $b$, since the principal parts at each finite stage and finite order are of finite type. Thus the formal calculation retains the induced operators as well. In the reverse direction a finite-stage operator on a thickening gives one by precomposition with restriction. This is the filtered-union description (348)--(349) of \cite{BD}. We never put a smooth differential-operator theory on a singular Schubert variety.

\begin{testlemma}[Affine projection]\label{aff}
There is a finite affine open cover of $Z$ such that on the formal open $V$ over any nonempty intersection, $(q|_{V\times U})_\cdot$ preserves $D$-equivalences of arbitrary differential complexes supported as above.
\end{testlemma}
\begin{proof}
The formal neighborhood is formally smooth since $X$ is, and a nilpotent lifting leaves the reduced image unchanged. It is countably presented by finite type stages, using lattice bounds and the thickenings in them. Over an affine open of $Z$ these are affine, by affineness under nilpotent thickening. On each connected piece use \cite[\S\S7.12.21--23]{BD}. The formal affine is a formally smooth Jacobian model in finitely many ordinary and formal coordinates, possibly with a countable formal disk factor. Localize on a nonvanishing Jacobian minor. Differentiating the equations solves for the eliminated directions, and the resulting coordinate derivatives commute since their commutators kill the free coordinates. Include the formal disk derivatives. The countable coordinates of the disk tend to zero in the stage topology. A derivation into discrete coefficients that factors through a finite stage uses only finitely many coordinate directions. Choose finitely many of these opens. Intersections are affine by separatedness, and the coordinates restrict. We may localize $U$ as well.

Take the cone $F$ of a $D$-equivalence. Put
\[
 N^\bullet=\Gamma(V\times U,D_{V\times U}F),\qquad
 B^\bullet=\Gamma(U,D_U(q_\cdot F)),
\]
where here $q$ is restricted to the product. Then $N^\bullet$ is acyclic since sections of discrete modules on the affine formal product are exact, applied to the \emph{right} module structure. This follows also from the discrete-module description in \cite[\S7.11.4(ii)]{BD}. Restriction of operators to functions pulled from $U$ is a chain map $N^\bullet\to B^\bullet$, since restriction on the argument commutes with composition on the value.

Let $\partial_i$, $i\in J$, be the vertical coordinate derivatives. As graded spaces with their indicated right polynomial action,
\begin{equation}\label{poly}
 N^j=\bigoplus_{\alpha\in\mathbb N^{(J)}}B^j\,\partial^\alpha,
 \qquad
 B^\bullet=N^\bullet\Big/\sum_{i\in J}N^\bullet\partial_i .
\end{equation}
Indeed, expand operators with coefficients on the left and vertical derivatives last. The order symbols give the symmetric algebra by \cite[Proposition 7.11.8]{BD}. For the product, the horizontal symbols give precisely those on $U$ with coefficients $q_\cdot F^j$ by the projection formula for finite order operators. Vertical monomials lift by composition, and induction on order gives the claimed expansion and uniqueness. Equivalently one can use horizontal coordinates on $U$ too. Restriction kills all positive vertical monomials. Continuity is built into (349). A composition may require a thicker stage, but on these quasi-compact formal affines each section has a finite expansion. The first equality is graded only. In particular the differential may create new vertical monomials.

For a finite $I\subset J$ put $N_I=N/\sum_{i\in I}N\partial_i$. If $j\notin I$, right composition gives a short exact sequence of complexes of vector spaces
\[
  0\longrightarrow N_I\xrightarrow{\ \cdot\partial_j\ } N_I
          \longrightarrow N_{I\cup\{j\}}\longrightarrow 0 .
\]
Injectivity is termwise by \eqref{poly}. Commutation of the derivatives and the composition definition of the differential make the map well defined and a chain map. Starting at $N_\varnothing=N$, induction proves acyclicity for every finite $I$. The filtered colimit along the quotient maps is $B^\bullet$ and is exact. Testing on the affine base proves the lemma. This proof needs neither a convergence assertion for an infinite Spencer complex nor an acyclicity assertion on each singular thickening.
\end{proof}

\begin{testlemma}[Finite width]\label{width}
On the product chart, $q_\cdot$ computes $Rq_\cdot$ on complexes $F$ with $R^b q_{\OO,*} F^j=0$ for $b>0$ and all $j$, where this condition concerns graded quasi-coherent terms only. In particular it preserves $D$-equivalences between such complexes.
\end{testlemma}
\begin{proof}
Use the finite alternating \v Cech resolution $C(F)$ on the preceding opens, extended by open direct images. The augmentation is locally contractible on its cone by inserting an open containing the point, with alternating signs. This homotopy is graded $\Omega$-linear and hence survives differential induction. The terms are relatively acyclic by affine intersections. The functor $q_\cdot C$ sends $D$-equivalences to $D$-equivalences by Lemma~\ref{aff} and the finite filtration by cover degree. This constructs the right derived direct image on the chart. In detail, the relatively acyclic class is stable under shifts and cones and the augmentation gives a functorial replacement into it. For $F$ in that class, apply $D_U$ to
\[
                         q_\cdot F\longrightarrow q_\cdot C(F).
\]
The augmented rows for fixed internal degree are exact by the assumed vanishing and flatness of $\D_U$ over $\OO_U$ on the left. Only the row maps need be $\OO_U$-linear before induction. The width is uniformly bounded by the number of opens. Hence the total cone is acyclic, for instance by eliminating the highest cover component of a cocycle successively by row primitives. This also proves agreement with the loose-complex prescription of \cite[\S\S7.3.11,7.11.14--16]{BD}. The same proof for $U$ a point computes local sections.
\end{proof}

\subsection{A common equivariant resolution}\label{common}
The finite cover used for testing need not be invariant. We now give a single replacement that carries the actions and works on both sides of the comparison. Let $P$ be the product of the origin-preserving coordinate groups with their theta lifts, $\mathfrak l$ the product of full coordinate Lie algebras, and $A=\mathcal K\rtimes P$ (only in this construction $A$ denotes a group). Use the affine opens $U_i$ of $Z$ above, understood also on its formal neighborhood. Take the augmentation to $\widehat X$ of the nerve of
\[
 V_0=\coprod_i\{(a,x)\in A\times\widehat X\mid a^{-1}x\in U_i\}
                      \longrightarrow\widehat X .
\]
Write $\pi_q:V_q\to\widehat X$ for its terms, with $q+1$ parameters. Only in this subsection and the ensuing resolution formulas does a subscript $q$ denote nerve degree.

\paragraph{Geometry and actions.}
Use a faithful representation and the bounds between the two standard lattices $v^m L_0$ and $v^{-m}L_0$ to exhaust each Grassmannian. The closed realization in the linear Grassmannian uses affineness of the reductive quotient \cite[\S4.5.1, (221)]{BD}. These bounds and the thickenings of $Z$ in them are stable under the positive group and origin-preserving coordinates. Work at one such thickening $X_n$. For fixed indices the incidence space is given by
\[
      a_i u_i=a_0u_0\quad(1\le i\le q)
      \quad\text{in}\quad A^{q+1}\times\prod_{i=0}^{q} U_{j_i,n},
 \qquad U_{j,n}=U_j\cap X_n .
\]
It is closed by separatedness, so affine, including for the affine proalgebraic parameter group. Its map to $X_n$ is affine by the affine diagonal. In the variables $(a_i,x)$ it is open in a product over $X_n$ and formally smooth over it. The opens are interpreted by their underlying loci. The construction is compatible with increasing $n$. The estimates apply equally to products.

The simultaneous left action on all the parameters and on $x$ defines $A$-equivariance. For the infinitesimal coordinate action the point $x$ has its actual action. On $a=(k,p)$ a coordinate change $f$ infinitesimally over the identity acts by
\[
            (k,p)\longmapsto(f(k),\,r(f\circ p)),\qquad
            r(b)=b\circ\tau_{u},\quad b(u)=0,\quad \tau_u(v)=v+u .
\]
Here $f(k)$ means the genuine action on arcs in the same convention as on $X$. For changes with nilpotent constant part the root $u$ in the nilpotent ideal exists uniquely by successive lifting since the linear coefficient is a unit. For the coordinate factor the quotient here is by right translations only. Indeed $b=r(b)\circ\tau_{-u}$, so $r(f\circ r(b))=r(f\circ b)$. The action on the arc factor is by the original $f$ even when $r(f)$ differs from $f$. In particular the parameter action is compatible with conjugation of the arc action. This is the action on the coordinate quotient by right translations, as $r(b\circ\tau_w)=r(b)$. It gives the Lie relations and the ordinary left action when $f$ preserves the origin. The theta lift across nilpotents is unique by étaleness. Compatibility with left multiplication by $\mathcal K$ follows from $f(k_1k_2)=f(k_1)f(k_2)$. The infinitesimal maps preserve the open conditions since they preserve underlying points, though they can increase a lattice bound or thickening order. These formulas are compatible with dropping parameters. They act on the formal union, not on a prescribed jet truncation.

\paragraph{The resolution.}
For an $\Omega^!$-complex $Q$ use
\begin{equation}\label{nerve}
   RQ=\operatorname{Tot}^{\oplus}_{q\ge 0}
       \pi_{q,\cdot}\pi_{q,\Omega}^{\bullet} Q ,
   \qquad d_{\rm tot}=\delta+(-1)^q d .
\end{equation}
Here $\pi_{q,\Omega}^{\bullet}$ denotes extension of differential forms. On each open in the product this adds the forms of the parameter factors, unions of their finite jet forms. Pushforward uses ordinary sections on the affine preimages. This formula defines a discrete complex by the stage rule in \cite[\S7.11.12]{BD}. In degree $q$ a base form of degree $r$ acts with the shift sign $(-1)^{qr}$. For strong $\mathcal K$-equivariance the contraction before the shift is the sum on the parameter forms and on $Q$, multiplied after the shift by $(-1)^q$. Thus the Cartan relations follow on each product open and the face pullbacks intertwine the operators. Equivalently this is pullback of the action isomorphism including group differentials. The group action with the weak coordinate Lie action is the one just constructed. Affine pushdown commutes with these actions by product base change. In particular $R$ preserves the symmetry data of \cite[\S7.9.2]{BD}.

On $U_j$ insert $(1,j)$ as the first parameter. On the augmented complex, with $Q$ in nerve degree $-1$, pullback by this insertion gives $h$ with $\delta h+h\delta=1$ and $hd=dh$ before total signs. Hence $d_{\rm tot}h+hd_{\rm tot}=1$, and $h$ is graded $\Omega$-linear. The operation preserves finite sums. The map $Q\to RQ$ is a $D$-equivalence because the homotopy on its cone survives $D$, by postcomposition. The contracting sections need no equivariance, since the equivalence is tested on underlying complexes. Equivariance of the augmentation itself is essential.

Each graded term of $RQ$ is loose on the formal support. Indeed one may tensor by a flat pro-coefficient on the support and use the affine projection formula at each thickening. Higher cohomology vanishes on the affine incidence spaces. Filtered unions and sums preserve this calculation, as one sees on a fixed finite affine cover of the support. This argument applies also to a smaller closed support by restriction to its thickenings, or to a containing support by restricting the coefficient. The kernel is represented on $X$ by descent on the right, with its left action. On $X$ put $L_M=M_{\mathcal G/\mathcal K}$, the flat infinitesimal coefficient of \cite[\S\S7.8.2,7.14.1]{BD}. Flatness of its graded pro-module follows on the frame torsor from the line times the vector space $M$ and descends on each stage. Ordinary $M$ has no input homotopy operators. Therefore
\[
 R\mathcal A\otimes L_M=R(\mathcal A\otimes L_M),\qquad
                  Q_M=\Gamma(X,R\mathcal A\otimes L_M)
\]
compute the resolved coefficient and local convolution, respectively. The first equality uses pullback with the coefficient connection and the affine projection formula. For the second, apply Lemma~\ref{width} with point base. Tensor with a flat left differential coefficient preserves $D$-equivalences: the induced right complex is the tensor of the original induced complex with the coefficient, using the \emph{right} function structure of the induced complex and the diagonal right action
\[
        (n\otimes e)\xi=n\xi\otimes e-n\otimes\nabla_\xi e .
\]
Indeed extend the order-zero identification by the right action. On an order-zero generator $f\otimes e$ the term $\sum_i(dx_i f)\otimes\nabla_i e$ cancels the negative connection term from the right action by Leibniz and the associated order symbols give the identity. This argument is local and uses only finite-order operators on discrete coefficients. It also shows why graded flatness alone, with no coefficient connection, would not define the comparison.

\subsection{Resolution on the correspondence}\label{relative}
Let $\mathcal B=M_A\times Y$. Let $m:\mathcal Z\to\mathcal B$ be the output projection of the modification correspondence with the prescribed formal support. In output coordinates this is the twist of $\widehat X$ by frames and coordinates. Indeed on the action space the change $(g,x)\mapsto(g,gx)$ makes the simultaneous right frame relation into the right relation on $g$ alone. The remaining left action changes the output frame. 

Smooth affine output charts $U$ of finite type may be taken with actual compatible full frames. On the leg configuration choose local parameters étale locally, including the finite theta data. On smooth affine charts for the bundles, trivialize the finite frames étale locally. For each successive order the lifts form a torsor under a vector bundle, and $H^1$ of this bundle on the affine chart vanishes. Choosing lifts successively gives a section of the inverse limit on that same chart. This proves the required local product presentation $\mathcal Z_U=\widehat X\times U$. It asserts no horizontality of the section.

Twist the incidence spaces in \eqref{nerve} by these same torsors. Write $\pi_q^{\mathcal Z}$ for the resulting maps and $R_{\mathcal Z}$ for the analogous resolution of a correspondence complex $T$. Use \emph{absolute} forms on the charts. For each $q$, each supporting thickening and each trivializing affine $U$, both $\pi_q^{\mathcal Z}$ and $m\pi_q^{\mathcal Z}$ are affine there. Thus every graded term of $R_{\mathcal Z}T$ is acyclic for the graded projection over $U$, by the same affine and finite-cover argument. This holds for arbitrary $T$ with the given support, even when the original localization representative is not loose. The local contraction uses the actual pullback on absolute forms, including the derivative of the local section. It proves $T\to R_{\mathcal Z}T$ is a $D$-equivalence on the smooth charts.

It follows that
\begin{equation}\label{actual}
                        Rm_\cdot T \simeq m_\cdot R_{\mathcal Z}T .
\end{equation}
Here is the descent justification. Smooth changes of output chart commute with the underived construction. On graded modules extension by forms is locally flat for smooth maps, by splitting the differential sequence, and sections on the fiber commute with that extension by a finite affine equalizer on the support and filtered unions. The base-change maps are maps of differential complexes by naturality of pullback, independent of the graded splittings. The terms and augmentations are therefore Cartesian and the construction satisfies the cocycle before localization.

Smooth refinements of the chart also preserve and jointly detect $D$-equivalences with the formal factor present. Locally factor a smooth map through an étale map to a projection adding finitely many affine coordinates. For the projection the induced pullback has the extra exterior factor $D_{\mathbb A^d}(\Omega^\bullet_{\mathbb A^d})$ by product symbols and Leibniz. Its only cohomology is the canonical right module in degree $d$ by the finite Spencer computation \cite[\S7.2.8]{BD}. For an étale map induced pullback is extension on the right function structure, by étale extension of operators and comparison of order symbols. In both cases one gets smooth pullback of cohomology with the usual dimension adjustment, so detection on a cover follows by faithful flatness.

 Lemma~\ref{width} on the charts shows that $m_\cdot$ preserves $D$-equivalences between these replacements. More explicitly take the class with termwise vanishing of higher graded direct images on the trivializing charts and their smooth affine refinements. This class is closed under cones, contains the replacements, and has the functorial weak equivalences into it above. For two choices of resolution, resolve twice and use the two augmentations between objects of this class. Their images are $D$-equivalences. This is the right-derived construction and agrees with computing by a loose replacement on the charts. We are not gluing maps specified only up to isomorphism in local derived categories.

For the entire base use the increasing quasi-compact opens in \cite[\S\S7.3.12,7.11.18]{BD}. The input image of the bounded correspondence over a quasi-compact output open lies in a quasi-compact input open, since the supporting family is quasi-compact there and nilpotents do not change the underlying image. Use increasing input opens containing those images. Here the localization complex is a single Cartesian representative restricted to these opens. The formulas commute with restriction. For a constant support exhaustion the telescope in \cite[\S7.11.18]{BD} reduces to that representative's pushdown since the difference of identity and forward shift on the direct sum is injective with cokernel the constant value, by finite-support summation. No infinite product is involved.

\paragraph{Input test before direct image.}
We check that the strict exterior product respects changes of representative. Choose a full \emph{input} frame on a smooth affine chart $U$ as before. Put $\bar X=\mathcal K\backslash\mathcal G$ completed along the inverse support, $F_0$ the kernel on $\bar X$, and $T_0$ the input on $U$. The two quotient presentations detect the same kernel equivalences by \cite[\S7.11.17]{BD}. Taking the left quotient on $(g,x)$ first and using the chosen input frame for the remaining relation gives the following chart description of the integrand. Descend $F_0$ by coordinates, take the absolute complex for its leg connection, pull this family back along $U\to Y$, and tensor over base forms $\Omega_U$ with $T_0$. Changes of input frame use strong equivariance.

Use coordinates $u_i$ on $U$, and vertical coordinates $z_j$ as in Lemma~\ref{aff}. Write the horizontal lifts as $H_i=\partial_{u_i}+v_i$ with $v_i$ vertical and write $A_i$ for their lifts on the relative kernel, including base differentiation. These come from the flat coordinate structure of \cite[\S\S7.9.3--4]{BD}. Each $A_i$ commutes with the relative differential and acts on relative forms by the lift of $H_i$. Put $N=D_{\bar X} F_0$ extended in the $U$ direction. Its induced weak action $A_i^N$ acts on coefficients by $A_i$ and on the operator factor by commutator with $H_i$. Set
\[
                       \nabla_i n=A_i^N n+n v_i .
\]
This is a flat left base connection commuting with constant right vertical operators. Indeed $[A_i^N,R_P]=R_{[H_i,P]}$ for right multiplication $R_P$, and $[R_v,R_w]=-R_{[v,w]}$. The curvature vanishes by $[H_i,H_j]=0$ and $[A_i^N,A_j^N]=0$.

The induced right complex of the integrand identifies with
\[
                   N\otimes_{\OO_U}D_U T_0 ,
\]
using the right function structure of $D_U T_0$, the tensor differential, vertical right action on $N$, and base right action
$(n\otimes b)\partial_{u_i}=n\otimes b\partial_{u_i}-(\nabla_i n)\otimes b$.
Send each order-zero generator $f\otimes t$ to the corresponding tensor and extend by right operators. This gives a graded isomorphism by ordering horizontal derivatives last and filtering by their number. The correction $-\nabla_i$ decreases this number even if it raises vertical order. In the differential the horizontal coefficient of $f$ contributes $A_i f$. The absolute form $dz_j$ is the relative lift plus $\sum_i v_i(z_j)\,du_i$. Thus vertical operator symbols contribute the additional $f v_i$ in the coefficient of $du_i t$, where $f v_i$ denotes right composition in $N$. These terms have the common tensor sign $(-1)^{|f|}$ after putting $du_i$ on the second factor. They cancel the $-\nabla_i f$ from the horizontal symbol. All identities are on discrete sections, with finite sums on a sufficiently large stage. This proves the chain assertion.

After forgetting the twisted operator action we thus have the exterior product of the two induced complexes over $\C$. On product affines tensor over a field preserves quasi-isomorphisms with direct-sum totalization, even unboundedly, since acyclic vector-space complexes are contractible. This proves invariance under changing either representative. This input test uses the classical presentation of the correspondence independently of the output transport.

\subsection{Matching the two calculations}\label{matching}
\begin{proof}[Proof of Proposition~\ref{comp}]
Let $T$ be the ordinary correspondence integrand for $\mathcal A$ acting on the localization complex of $M$. Use the classical identification of this integrand with the descended exterior product as in \cite[(319), \S\S7.9.4,7.11.18]{BD}. We must identify the \emph{representative} in \eqref{actual}. There are three points to check.

\smallskip
\noindent\emph{(a) Pulling the replacement through the integrand.}
Before residual output descent, the output presentation is $X$ times the space of full frames, with parameters understood. On this space the resolved incidence is the pullback of $V_q$ over $X$. On the initial action presentation it is the pullback by the same $g\mathcal K$ coordinate, since the change of variables fixes $g$. In particular the map of Lemma~\ref{transport} is also linear over the group forms: $U$ in that lemma fixes the group variable, and $J$ has degree zero and commutes with multiplication by group forms. It extends to every nerve term and commutes with the face maps.

On the output presentation, after right descent, the graded integrand has the factors
\[
           (\mathcal A\otimes L_M)\boxtimes
                            (C^\bullet_{\PP}\otimes B)
\]
in relative coordinates, with the common shift understood. Here $C^\bullet_{\PP}$ is the graded geometric Clifford factor. This is a statement about graded objects. The total differential includes the coefficient connection and localization with the transported affine action, by \eqref{cartan}. The latter acts on the coefficient in the $X$ variable by the order-zero action of \cite[\S7.8.2]{BD}: the difference between the weak translation action and the connection action cancels the derivative of functions. The kernel differential retains its own derivatives. Pulling back to the incidence spaces adds the parameter forms and pulling down there replaces $\mathcal A$ by $R\mathcal A$. Indeed on a product this is the affine projection formula, computed over the ground field for the other graded factors. The differentials agree by the just described actions and Leibniz. Thus the replacement here really is $R_{\mathcal Z}T$, even without a looseness assumption on the second input.
For precision, on a form of an auxiliary incidence parameter the infinitesimal positive arc translation is the ordinary Lie derivative, equal to the commutator of the de Rham differential with contraction. Hence that factor contributes zero to the difference of actions and still contributes its contraction to strong descent. For a general Laurent mode the transported coefficient action is on $L_M$ alone, extended linearly over the parameter forms. This requires no action of the full loop group on the incidence cover. For coordinate changes the derivative of the parameter is retained as in (b).

\smallskip
\noindent\emph{(b) Moving parameters.}
In (a) use the relative calculus on the coordinate torsor with the $(\mathfrak l,P)$-action. The incidence maps intertwine that action, including translations, and every face does too. In the associated family these are horizontal maps. Passage to the absolute complex of \cite[\S7.9.3]{BD} commutes with the pullback by such a map and with the affine pushdown used here. To see this, split forms into base and relative forms using the flat structure on the family before frame descent. Pullback tensors the relative complex by relative forms. With base forms first, the identification $\Omega_Y(RQ)\to R(\Omega_Y Q)$ moves a base $r$-form across nerve degree $q$ with sign $(-1)^{rq}$. This interchanges the face and base differential conventions in \eqref{nerve}. The same shift sign applies to other graded factors moved across a nerve degree. The base differential is the de Rham differential for the induced connection along $Y$, which commutes with the pullback by horizontality. For pushdown the same splitting tensors by the finitely many locally free base form bundles and the connection operates on sections by restriction. This is also the absolute extension of forms and ordinary pushdown, respectively, by the two Leibniz rules. Thus the relative resolution becomes the absolute resolution above. Frame descent of this assertion uses the strong action on the relative factors and its compatibility with the parameter connection. After this conversion the local contraction can be tested with absolute forms even in a nonhorizontal trivialization. No relative contracting homotopy is asserted to be horizontal.

\smallskip
\noindent\emph{(c) The remaining frame descent.}
The following elementary base change is all that is needed through the pro-torsor. On a trivializing chart let $p:\mathcal K\times U\to U$ be the frame projection. Write $\widetilde p$ for its pullback to the chart of the correspondence and $\widetilde m$ for the lifted output map. For an actual differential complex $D'$ supported as above, the map
\begin{equation}\label{strict}
  p_\Omega^\bullet\,m_\cdot D'
     \longrightarrow \widetilde m_\cdot\,\widetilde p_\Omega^\bullet D'
\end{equation}
is a strict isomorphism. In product coordinates both sides on affines add the factor $\Omega^\bullet(\mathcal K)$ with its differential. This is an algebraic union of finite jet forms. Compute sections by a finite equalizer on the supporting thickenings. Tensor over $\C$ and filtered unions commute with this equalizer, and direct sums are used in each total degree. The same calculation holds for the two frame factors on the double overlap. This is an underived calculation on a specified complex. There is no derived category on the pro-frame in the argument for \eqref{actual}.

Apply \eqref{strict} to the replacement. On full output frames sections in $X$ give exactly $Q_M$ tensored with $C^\bullet_{\PP}\otimes B$, with the differential of localization on $Q_M$. Indeed, in each graded degree this is the preceding finite-equalizer argument for the external factors. The local differential acts on the first factor by the differential of $Q_M$. The affine operators are the ones inducing the action on $Q_M$, and the remaining geometric operators act on the frame factor. These identities commute with taking sections. To check finiteness, a section on each of finitely many affine pieces uses finitely many coefficients on a supporting stage. The positive lattice annihilating these in the transported action can be taken uniformly deep on that finite collection, using the bounded loop and inverse and continuity of the lifted action. One may check this on local lifts to the positive-frame torsor. The arc action and the contractions on the resolved kernel are algebraic on sections, using only finite jet forms on each parameter factor. The discrete Clifford calculation of Section~\ref{chain} then applies. For the leg differential the action on sections is the one in (b). This proves the desired equality of complexes on full frames, including the connection.

The residual left contractions in Lemma~\ref{transport} are precisely the sum of the geometric contraction and the contraction on $Q_M$ of \cite[\S7.14.6]{BD}. Consequently this is an isomorphism with strong descent data. In a trivialization one can evaluate a \emph{strict} pulled-back isomorphism at the identity section by extension of scalars along $\Omega^\bullet(\mathcal K)\to\C$. This recovers the chart map. On changing the frame by $k:U\to\mathcal K$ one must pull back the entire action isomorphism along $(k,\id)$, including $dk$. The group cocycle gives equality on triples. Since the isomorphism was constructed before choosing sections, the recovered maps agree under descent. This uses neither exactness of ordinary invariants nor the assertion that evaluation preserves arbitrary $D$-equivalences. The descended complex is $\Delta(Q_M)$ by construction. Together with \eqref{actual} this gives the claimed comparison, subject to the following descent check.

\paragraph{Verification of the descent map in (c).}
Here are details of the last descent, which also apply to (a). For a strong action on a complex $D'$ write the action identification in the direction from the pullback by the action to pullback by projection. To test equality of two such maps on sections of the original complex it suffices to check the group-degree-zero coefficients and their iterated contractions by invariant group fields. Indeed these recover every coefficient of a differential form on the group. On a finite jet group invariant forms trivialize the cotangent bundle, so this test works over an arbitrary coefficient module, including one with nilpotents. For the pro-group take a common jet level for the finitely many group forms in the two values and lift the testing fields. There is no requirement that the entire complex factor through one jet group.

In degree zero the required square for $\Phi$ is ordinary equivariance. Contracting in a group direction on the action side inserts the corresponding infinitesimal action contraction, transported by the group element. This follows by right translating the test tangent to the identity and using the action cocycle, or by differentiating the action map on forms. On the coefficient it is the defining strong contraction. The two identities in Lemma~\ref{transport} therefore give the square with one contraction. Iteration gives the square in every degree, with the exterior signs, since the identities hold on all sections. For the product of the two frame groups the mixed contractions anticommute, and the same argument applies. It also applies to the parameter forms in \eqref{nerve}, with their shifted contraction. Thus descending first by one frame group gives the same residual action map as descending in the other order.

Explicitly, for a trivial torsor choose the identity section $s$. Pull the action identification back along $(k,u)\mapsto(k,s(u))$. It identifies the original complex on the torsor with extension by group forms of its restriction along $s$, since $(k,u)\mapsto k s(u)$ is the trivialization. The cocycle identifies its two pullbacks with projection descent. The same formula applies to a map respecting the action identification. If $s'=k(u)s$, the comparison of restrictions is obtained by substituting $k(u)$ in this very formula, pulling back the group forms too. On the next overlap the two substitutions compose because
$(hk)^{-1}d(hk)=\Ad_{k^{-1}}(h^{-1}dh)+k^{-1}dk$.
In particular the construction respects the absolute differential used in (b). This argument uses actual inverse maps of graded modules with differentials. No acyclic cone is specialized along $s$.
\end{proof}

\paragraph{Naturality with a varying coefficient.}\label{varycoef}
We record a functoriality of the proof needed in Section~\ref{theta}. Write $Y$ for the configuration of moving disks. Let $D$ be a vector space with the coordinate pair action, algebraic for the positive group, with continuous infinitesimal action, and with trivial loop action. Let $D_Y$ be its associated flat coefficient. We allow an infinite-dimensional $D$ that is a union of finite-dimensional positive-group subrepresentations. They need not be stable under translations. Then the comparison also applies to $D\otimes M$ and is the tensor of that for $M$ with $D_Y$. It commutes with any morphism $D\otimes M\to M$ of ordinary inputs respecting all the actions.

Indeed on the coordinate torsor, in the relative calculation, pull the coefficient out in each term. In Lemma~\ref{transport}, $U$ and the contractions act as the identity and zero, respectively, on this auxiliary factor. The vertical differential is unchanged. In \eqref{nerve} the same parameter spaces, augmentation and faces work. Each affine pushdown and the finite equalizer for sections commute with tensoring by $D$, as do the direct sums used for totalization. The transformation under a coordinate change is diagonal, so the calculation descends, and the absolute differential adds the connection on $D_Y$ by Leibniz. Thus each claimed square commutes for the whole input map, even when its individual matrix entries in a coordinate chart are not horizontal. On the ordinary chart the associated coefficient is locally free, possibly of infinite rank, in a coordinate trivialization. Forgetting its connection is sufficient to test exactness. Each section and each first derivative involve finitely many entries. This argument does not exchange an inverse limit with tensor product.

For the schematic realization in Section~\ref{ambient}, both projections preserve the leg. On the input chart induction with an extra flat coefficient uses the diagonal action displayed after \eqref{nerve}. In the graph comparison the restriction of arguments and the Taylor substitution are over the leg, and commute with the auxiliary coefficient. On the output the finite relative Spencer complex and affine cover commute with it as well. The absolute leg action is again diagonal. In particular the square is the one for the ordinary projection formula moving $D_Y$ through the transform. This addresses naturality on the actual bundle input, including maps acting there by differential operators.

\paragraph{Scope and failure tests.}
The two resolutions serve different purposes. The finite alternating complex proves the derived test. The equivariant nerve is unbounded and is justified by a local contracting homotopy and affine acyclicity. Arguing just from acyclic columns of an unbounded double complex would be unsafe. For example place $a_j,b_j$ in bidegrees $(j,-j),(j,1-j)$ for $j\ge0$, with vertical map $a_j\mapsto b_j$ and horizontal map $a_j\mapsto-b_{j+1}$. Every column is exact, but the direct-sum total has cokernel $\C$ by summing coefficients. Similarly, evaluation at a frame cannot in general be applied to weak equivalences. Over $\mathbb A^1$ the complex
\[
      [\,\C[t]\xrightarrow{t}\C[t]\longrightarrow\C[t]/(t)\,]
\]
with positive forms acting by zero is $D$-acyclic by flatness of differential induction. Extension along $\Omega^\bullet\to\C$ at zero leaves a nonzero leftmost cohomology class. These tests explain the order of operations above. The argument proves the indicated projection calculation and descent for the given strict integrand. It does not compare arbitrary enhancements of localization, or prove an assertion about support without a common bound.

\subsection{Comparison on a fixed finite support}\label{ambient}

A calculation on the open orbit alone would miss a possible discrepancy on its boundary. We work on the entire reduced orbit closure, retaining all supported coefficients on its thickenings. Independence of the smooth ambient is already stated in \cite[\S7.11.6]{BD}. We give the comparison maps because we need their behavior under changes of presentation and on complexes of unrestricted length.

\begin{testlemma}[Two ambient spaces]\label{two}
Let $q:\mathfrak X\to U$ be the product formal chart of Section~\ref{proj} over a smooth affine output chart, with reduced support $S=Z\times U$. Embed $S$ over $U$ as a closed subscheme of a smooth separated finite type $p:W\to U$, for example by a projective lattice embedding. In the discrete right-module convention there is an exact equivalence with right modules on $W$ set-theoretically supported on $S$. Write $N_W$ for the image of $N$. For an absolute differential complex $F$ on $\mathfrak X$, with $N=D_{\mathfrak X}F$, one has naturally
\[
                    D_U Rq_\cdot F \simeq p_{*,\DR}N_W .
\]
This comparison respects changes of embedding, product frames and smooth base charts with their usual shifts. The underlying support equivalence is absolute and commutes with the smooth refinements of total spaces used on the input and output atlases.
\end{testlemma}

\begin{proof}
\emph{1. A disk with discrete coefficients.}
Complete $\mathfrak X\times_U W$ along the diagonal $S$, obtaining $\mathfrak P$ with projections $a,b$ to $\mathfrak X,\widehat W_S$. Locally each projection is a formal disk, possibly countable for $b$. Indeed restrict to an affine open on the support and a relative coordinate neighborhood in the other factor. Lift the given map on the reduction successively across the affine nilpotent stages of the first factor by relative formal smoothness of the other. A cofinal sequence suffices. Subtract the section in free relative coordinates. Given the differences one recovers the eliminated coordinates uniquely over each nilpotent extension by the invertible Jacobian minor, as in \cite[\S\S7.12.21--23]{BD}. In a countable factor both points have only finitely many nonzero disk coordinates on each affine test stage. Conversely differences with that property and jointly nilpotent there give a point of the completion. No retraction onto $S$ enters this argument.

For a disk projection $a$ let $C_a P$ be the sheaf quotient by images of vertical fields. In disk coordinates $y_i$ this is the quotient by $\sum P\partial_i$. Indeed $n(f_i\partial_i)=(nf_i)\partial_i$, and the coefficients in a countable vertical field tend to zero on the stages, so the sum is locally finite on a discrete section. For $P_0=\bigcap_i\ker(\cdot y_i)$ we have
\[
                 P=\bigoplus_{\alpha} P_0\partial_y^\alpha,\qquad
                 P_0\xrightarrow{\sim} C_a P .
\]
Here and below indices have finite support. Each section locally involves only finitely many $y_i$ acting nontrivially and is killed by a power of their ideal. In maximal surviving total degree $d$ extract the coefficients by multiplying by $y^\alpha/\alpha!$ for $|\alpha|=d$. These belong to $P_0$. Subtract their derivative words and descend in degree. The relations $[\partial_i,y_j]=\delta_{ij}$ give uniqueness by the same procedure.

Projectable fields normalize vertical fields and their lifts differ by vertical fields. Thus the quotient has its intrinsic base action. In product coordinates the displayed splitting respects the horizontal action. A morphism of quotients extends uniquely by the displayed words. It respects functions by finite Taylor expansion on each word, and respects horizontal and vertical derivatives. These checks suffice for the discrete action by the finite-order symbol expansion \cite[(349), Proposition 7.11.8, \S7.11.10]{BD}, applied on each section as in \eqref{poly}. In particular the quotient is fully faithful and exact, since in a fixed splitting maps act coefficientwise.

For essential surjectivity take the zero section $i$. For a discrete quasi-coherent base coefficient $L$, restriction of the argument of an operator gives
\[
           C_a D_{\mathfrak P}(i_* L)\simeq D_{\mathfrak X}L
\]
by the expansion in disk derivatives with coefficients on the left. Here induction of an individual coefficient means its sheaf of differential operators. Any discrete module has a presentation by two induced ones. Use the action from induction of the underlying module over functions, surjective by order zero, and do the same for its kernel. Lift the arrow by full faithfulness and take its cokernel. The local inverses with their identifications glue uniquely by full faithfulness. This also proves the assertions for $b$.

Set $N_W=C_b C_a^{-1}N$. On a finite smooth ambient the completed description gives precisely the ordinary supported modules. Locally functions act by finite jets on each section and coordinate derivatives act by the ordinary relations. In particular an order $r$ operator with image killed by $I^l$ kills $I^{l+r}$ for the support ideal $I$. For three ambients use the completion of their product along $S$. Successive eliminations are quotient by the sum of the two vertical images, in either order, as seen in product coordinates. This gives the transition isomorphism, with the cocycle on four factors by the very same quotient. For finite ambients this is the usual change of embedding by Kashiwara's equivalence, since for a graph the inverse adjoins free normal derivatives. Compare \cite[\S\S2.5,4.2,5.5]{Cr}.

\emph{2. The map on induced terms.}
Locally lift $S\hookrightarrow W$ over $U$ to $h:\mathfrak X\to W$ as above and denote the graph by $i_h$. For $L=F^j$, lift $D_{\mathfrak X}L$ to $D_{\mathfrak P}(i_{h,*}L)$. Restricting the argument first to functions from $\mathfrak X$ gives the identification after $C_a$. Restricting instead to functions from $W$ gives
\begin{equation}\label{eq:graph}
               (D_{\mathfrak X}L)_W \simeq D_W(h_*L).
\end{equation}
Both assertions follow by expanding in the fiber derivatives of the respective disk projections, with arbitrary discrete coefficients. For the second projection the graph need not be a section. Locally on affine opens of $W$ each thickening in the source maps finitely there. Its reduction is closed and its finite nilpotent filtration has coherent graded pieces over the reduction. Thus $h_*L$ is quasi-coherent by passage to the filtered union. The finite-order operators in \eqref{eq:graph} agree with the ordinary ones by the jet observation above and finite generation of principal parts.

Here is the transition in \eqref{eq:graph}. For $h'$ agreeing on $S$, regard both operator sheaves as maps on functions with values in the same sheaf of vector spaces. They coincide. Indeed the commutator testing order for a function $c$ is
\[
       A\longmapsto A\circ m_c-m_{h^*c}\circ A ,
\]
where $m$ denotes multiplication. Changing the lift adds multiplication on the value by a difference. Such multiplications commute with all the tests. Locally the image lies in coefficients on one stage, where every product of $l$ differences vanishes for some $l$. Order $r$ therefore becomes at most $r+l-1$. Interchange the lifts for the converse. The same proof on $\mathfrak P$ applies to the two graph coefficients, using a common finite stage containing both graphs of the chosen coefficient stage. Both restrictions of arguments are unchanged. Hence the identity on maps is precisely the transition defined by the two quotients.

In particular the differential is carried to postcomposition by $d_F$, since both restrictions commute with it. More generally a map between induced modules acts by postcomposition with the differential operator obtained by applying it to the order-zero generators and evaluating at $1$. Indeed evaluation at $c$ follows by precomposing with $m_c$, and the order-zero generators generate by right composition. Locally the order bound on each generator follows from its image, with no global uniform bound needed. For such a map use the same graph for the two terms. This description also works on the completed product over $\C$ instead of $U$, using the same $h$. It gives identical functors and transitions on induced terms and their arrows, hence on modules by the functorial presentations in step 1. This explains why the support identification does not require a common projection on two atlases.

\emph{A point about arrows in step 2.}
For a right-linear map $T:D_{\mathfrak X}L\to D_{\mathfrak X}L'$ set $b(m)=T(m)(1)$, where $m$ is viewed as an order-zero operator. Then $T(m)(c)=T(mc)(1)=b(mc)$. Right composition gives $T(P)(c)=b(P(c))$ for every finite sum of derivative words $P$. The same identity holds after passage to the product graph. To see that $b$ still defines the required arrow there, commute it with multiplication by a product-chart function, restricting that function along the same graph on both sides. Each iterated commutator is the old commutator for the restricted functions. For a fixed generator its values lie in the finite jet bound for $T(m)$, since $b(mc)=T(m)(c)$. After restricting the argument to $W$, this gives exactly the transferred arrow. Thus the graph comparison on maps is valid also for the central insertions used below.

\emph{3. Direct image.}
The induced description gives the required acyclicity. For smooth $p$ the transfer bimodule is
\[
             \D_{W\to U}=\Oa_W\otimes_{p^{-1}\Oa_U}p^{-1}\D_U .
\]
Both $\D_W$ and $\D_{W\to U}$ are flat on the left over functions. Thus for $K=h_*F^j$ the derived tensor of $K\otimes_{\Oa_W}\D_W$ over $\D_W$ with the transfer is the ordinary tensor, by resolving $K$ over functions. The ordinary tensor is the quotient by the vertical derivatives, with its base right action. In \eqref{eq:graph} this simply restricts the operator to functions from $U$, by the relative coordinate expansion. Since $ph=q$, this is precisely restriction from $\mathfrak X$ to $U$ in \eqref{poly}. In particular it commutes with the differentials and the horizontal operators. The argument proves transfer acyclicity termwise for these representatives. It would be incorrect to infer exactness of ordinary de Rham image on arbitrary modules.

The canonical augmentation from derived to ordinary transfer is thus an equivalence on the complex. Indeed the relative Spencer resolution has finite width independent of $j$, so the exact augmented rows totalize to an acyclic complex even for unbounded $F$, by the finite-width argument of Lemma~\ref{width}. One may check this after forgetting the right base action, since the augmentation itself is canonical for bimodules. Use a finite affine cover adapted to both coordinate systems and the lifts on $S$. Intersections are affine by separatedness, as are their nilpotent thickenings. Transfer terms are acyclic there by quasi-coherence, and the quotient terms by the horizontal expansion with coefficients in $F^j$. The finite alternating complexes therefore compute the images on both sides, using Lemma~\ref{width} and the replacements there for $Rq_\cdot$. Their identification is the restriction just constructed. On a common refinement restrictions compose literally. For an extra finite ambient the two finite Spencer augmentations compose to augmentation by all the fiber variables, with the usual exterior interchange sign. This proves compatibility with the transition through the product ambient also in the derived comparison.

\emph{4. Moving frames.}
An isomorphism over $U$ transports the projections and their vertical fields, after relabeling the reduced support. It carries a chosen lift to a lift for the transported embedding. Compare to any other lift by step 2 and to any other embedding by the triple product. In finite relative coordinates the identification from $h+\delta$ to $h$ sends an order-zero coefficient $m$ to
\[
                   \sum_\alpha (m\,\delta^\alpha)
                               \partial^\alpha/\alpha! .
\]
Indeed evaluation on a function is Taylor's formula at $h$ with displacement $\delta$. The sign is positive in this right ordering. Every sum terminates on the coefficient stage. The formula extends by precomposition and successive identifications agree because they are identities on maps. This is an absolute calculation. Differentiation of the equality on functions differentiates the displacement too, so a parameter-dependent change includes the chain rule term. The strong frame action supplied in Lemma~\ref{transport} must still be used with its $dk$ term. No equivariant embedding of $S$ in a fixed $W$ is required.

\emph{5. Smooth charts.}
For a product extension of the base use the same lift times the identity. Restriction, transfer and the cover comparison commute with this extension by the product expansions. On differential complexes the added factor $D_{\mathbb A^d}(\Omega^\bullet_{\mathbb A^d})$ gives the canonical right line in degree $d$, as in the smooth chart calculation above. \'Etale restriction commutes by unique infinitesimal lifting and the order filtration. This proves smooth base change locally.

For the support equivalence we must also compare smooth charts of the \emph{total} space. Work with the absolute product of step 2. Locally a smooth atlas refinement adds finitely many variables $t$ followed by an \'etale restriction. The latter can also be used on the finite ambient near the new support. Lift a standard \'etale presentation from $S\times\mathbb A^d$ to $W\times\mathbb A^d$ and invert its Jacobian. The identification after completion over the original space is unique for the given reduction, by formal \'etaleness. Thus the following product calculation applies \'etale locally.

For $P=C_a^{-1}N$ take $P\bo\omega_t$ on $\mathfrak P$ with one set of new coordinates, where $\omega_t$ denotes the relative top forms with the preceding degree convention. Push by the diagonal $t_W=t_{\mathfrak X}$ into the enlarged completed product, adjoining the free normal derivatives. Projecting either way first eliminates these new normal derivatives, then gives the old quotient with the smooth factor. This identifies the two smooth pullbacks.

We check the dependence of this construction on the smooth coordinates. A common change on the two sides over $\mathfrak P$ simply reparametrizes the diagonal with the ordinary change of top forms. Two systems of coordinates chosen on the two sides have the same change on the new reduced support. After undoing one common reparametrization their discrepancy on the product over $\mathfrak P$ is therefore
\[
                  s(t)=t+\delta(t)
\]
with $\delta$ zero modulo the ideal of the reduced base, locally in the \'etale chart. On each base stage this ideal is nilpotent. Here the product description uses the two coordinate maps pulled to $\mathfrak P$ and the unique \'etale lift on the common reduction. In the enlarged product compare the graph $t_W=s(t_{\mathfrak X})$ with the diagonal. Its Taylor expansion in the $t_W$ derivatives gives the identity on eliminating those derivatives. On eliminating the $t_{\mathfrak X}$ derivatives instead it gives, writing $dt$ for the ordered top form,
\[
 f\,dt\longmapsto
 \sum_\alpha\frac{(-1)^{|\alpha|}}{\alpha!}
       \partial_t^\alpha(f\delta^\alpha)\,dt
       =(f\circ s^{-1})\det(D_ts^{-1})\,dt .
\]
Indeed on the diagonal the sum of the two coordinate derivatives acts by the right action on forms. The series is the formal transpose of substitution by $s$. To see the last equality algebraically, $s^*-1$ raises the nilpotent filtration. The finite binomial powers $(s^*)^u$ are multiplicative by polynomial interpolation from nonnegative integers $u$. Differentiating at zero gives the derivation $\log s^*$. Its transpose on densities is minus the Lie derivative, by the product rule. Exponentiating gives exactly pullback of densities by the inverse substitution. This proof works on every stage and hence with discrete coefficients. The graph computation for general $P$ follows as well by the induced presentations of step 1, since smooth pullback with dimension adjustment and normal extension are exact.

There is a useful direct check in an old direction $\xi$ lifted at fixed $t$. Write $T_s$ for the displayed map on densities, allowing coefficients in $P$. Then
\[
 (T_s m)\,\xi
     = T_s(m\,\xi)+
       \sum_i\partial_{t_i}\bigl(T_s(m\,\xi(s_i))\bigr).
\]
Here the outer $\partial_{t_i}$ is ordinary differentiation of the density coefficient. Indeed $(m c)\xi=(m\xi)c-m\,\xi(c)$ for a function $c$. Applying this to each $\delta^\alpha$ and lowering the differentiated index proves the formula including its sign. Compute with one common stage for $m$ and $m\xi$, or keep one extra power of the displacement before differentiation. A derivative need not preserve the ideal of a particular stage. The second term is exactly the vertical part of the coordinate change, since the right action of $v\partial_{t_i}$ on a density $g\,dt$ has coefficient $-\partial_{t_i}(gv)$. This verifies the horizontal intertwining before taking either old quotient.

Thus the discrepancy is precisely the ordinary Jacobian transition for the canonical right line. The graph identifications use absolute operators, so include derivatives along the old variables. These comparisons compose by substitution and the determinant chain rule, with the exterior sign for permuting blocks. They descend through the \'etale restrictions and agree on triple refinements. This proves the required smooth compatibility without comparing the input and output projections as maps to a single base.
\end{proof}

\paragraph{A change-of-frame test for Lemma~\ref{two}.}
Take a parameter $u$, fiber coordinate $x$ and two graph coordinates $Y=f(x,u)$ and $Z=g(x,u)$. In right normal order write $\eta$ for powers of $\partial_x$ placed before coefficients and $y,z$ for normal derivatives. For an induced coefficient free in $\eta$, with the base canonical right action, the ambient actions are
\[
 R_{\partial_x}=\eta-\partial_x-f_x y-g_x z,\qquad
 R_{\partial_u}=-\partial_u-f_u y-g_u z,\qquad
 R_Y=f+\partial_y,\quad R_Z=g+\partial_z .
\]
The derivative operators on the right of these expressions differentiate the polynomial coefficients. The two displayed field actions commute by equality of mixed partials. To divide out the $x$ derivative replace $\eta a$ by $\partial_x a+(f_x y+g_x z)a$ in coinvariants. If $y$ was eliminated first, use the induced rule with $y=0$ throughout. For instance on $\eta$ with $f=x^2+ux$ the old rule would erroneously reintroduce $(2x+u)y$. The quotient by a sum of images in the proof uses induced operators at every step. The same issue occurs for a base derivative on a moving graph. This is why the comparison uses projectable lifts and the corrected action, even for a graph with a section.

\paragraph{Identifying the integrand.}
We need the comparison only for the product of ordinary IC kernels applied to the localized vacuum. On an input chart, the calculation before Section~\ref{matching} identifies its induced complex with the exterior product of the vertical induced kernel and the induced input, with the specified horizontal correction. Both have cohomology in one degree after the vacuum calculation below. The first is the classical right intersection module in the finite support description. In fact changing ambient space preserves its restriction to the smooth orbit by the normal calculation and preserves the characterization by absence of subobjects and quotients on the boundary, by exactness and support. For the input quotient of the loop group use inversion and the corresponding opposite orbit. Exterior product with the bundle-chart input over the field commutes with the change of ambient by the same polynomial calculation. This argument allows nonholonomic bundle modules.

There is a connection issue even on that product. The ordinary IC kernel carries its canonical action of change of disk, before the separate critical line on the vacuum. For clarity, on its induced right module the difference of the weak infinitesimal action and the action coming from differential operators is linear over the vertical differential operators. In right notation this is $A_\xi^N+R_{v_\xi}$ with the signs of the input test. For constant disk Lie elements this difference acts by scalars on a simple IC module. Its bracket is the corresponding difference for the bracket, by the commutator calculation of the input test. Every power-series vector field is a bracket with $\partial_v$ by formal integration. Hence all these scalars vanish. Equivalently the underlying simple is given the canonical infinitesimal action, which exists by the right operator action, and origin-preserving coordinates act by the normalized equivariance on the orbit and intermediate extension. For the ordinary kernel the finite theta group acts trivially. The argument applies factor by factor. Thus in a coordinate chart the corrected base connection on the vertical IC is the constant one. Changes of frame use the strong arc equivariance, with the differential of the change included by Lemma~\ref{transport}. On a bounded reduced orbit closure these identifications on the heart are checked at finite jet level. Higher jet kernels are connected, and a map of smooth pullbacks of perverse objects along connected group fibers is determined by its identity restriction for constant products, by degree zero adjunction. One can also apply this to the IC factor before exterior product with the bundle input.

Consequently the induced integrand, in the finite support category, is exactly the twisted exterior product used for schematic convolution. This statement can be checked on the input atlas even though the direct image uses an output atlas. On their fiber product both are smooth pullbacks of the same supported heart calculation by Lemma~\ref{two}, with the relative dimension adjustments. Restrict to affine opens there. Smooth descent for the heart is effective and maps between its objects have no higher homotopies. The finite comparison uses the schematic projection formula after descent, or directly the transfer for the embedding into $W$ and $p$. In particular the comparison never pulls an equivalence back by a possibly nonflat section of the pro-frame torsor. It identifies the underlying ordered IC action. The separate identification of the particular factorization normalization is deferred to Lemma~\ref{top}.

\paragraph{A common atlas for the two operations.}
More explicitly, on the reduced support take the product over the input and output bases of their two smooth chart covers pulled back to the correspondence. Its two projections to the separate covers are smooth. Use the same construction in every bidegree of the two \v Cech nerves. Locally the projections add smooth coordinates followed by \'etale restriction. The two composites of the comparison of Lemma~\ref{two} are identified on this product by the quotient of the triple ambient by the sum of the vertical images. In particular no lift of a map from a singular support is specified as extra data. On the input cover, after restricting to the prescribed vertical support, the map is the identity on the induced bundle factor and the IC identification on the other factor. Normalize the latter on the open orbit. Its uniqueness follows by intermediate extension on the vertical factor alone. The control of group forms in (c) then gives its transition under a moving input frame. These comparisons agree on the double nerve by smooth compatibility and the cocycle for changes of lift. With smooth shifts removed, both supported objects are in the heart. Consequently equality of these maps gives the whole descent datum. On each output chart now apply the schematic direct image. Its comparison is the map of finite transfer resolutions in step 3 of Lemma~\ref{two}, compatible with further smooth base change. This is why no faithfulness assertion for direct image, or density assertion for holonomic input modules, is needed.

\section{The vacuum with its finite theta action}\label{theta}
This section gives a proof of the individual-label local input. The group convention matters. In \cite[\S1.1]{FG} the automorphic group is adjoint. In \cite[\S1.5]{R} it is simply connected. Applying the latter theorem directly to all components would leave a gap.

Let $Z=Z(G)$, $O=\C[[v]]$, $\zreg=\End(\mathbb V)$ at a single disk, and let $T_V$ denote the ordinary local spherical convolution for a finite dimensional representation $V$ of $G$. Its unit input is $\mathbb V$. The neutral Grassmannian is that for the simply connected cover $H_{\rm sc}$, by the central isogeny. For instance on reduced orbits this follows by lifting the arc action and using the same congruence and parabolic stabilizers. On formal neighborhoods the Lie algebras are identical and the central kernel is étale. The topological component is indexed by the coweight modulo the coroot lattice. The pulled-back extension with its positive splitting is the critical one at the same Lie level. Kernel elements of $H_{\rm sc}\to H$ act trivially on the neutral vacuum and its spherical constructions by the splitting. Thus neutral convolution, including its tensor maps, is the simply connected computation. Fix the oper normalization of \cite[Theorems 1.3--4]{R} throughout this argument. In particular \cite[\S\S5.1--5]{R} constructs the torsor with its action including nilpotent translations and defines its tensor maps by applying convolution to the evaluation maps out of the vacuum. These are exactly the maps below, since their values on pure tensors agree. On the neutral category $\Rep(G/Z)$ these give the tensor identification with evaluation on the universal adjoint oper. The moving theta choice lifts this oper to a $G$-oper, by \cite[\S\S3.4--5]{BD}. Denote its evaluation on $V$ by $E_V$. For center-trivial labels the choice of lift is immaterial.

\begin{lem}[Multiplicities]\label{mult}
In the classical local action one has
\[
 T_V\mathbb V\simeq\mathbb V\otimes_{\zreg} M_V,\qquad
 M_V=(T_V\mathbb V)^{H(O)} .
\]
The assignment $V\mapsto M_V$ is strong monoidal for the ordinary tensor product, with finite projective values. We need no assertion that this functor preserves a chosen braiding.
\end{lem}
\begin{proof}
Equations (282) and (335) of \cite{BD} give the cohomology of $T_V\mathbb V$ by twisted sections of the right intersection module. By \cite[Theorem 1.2]{FG} it is in degree zero. The action is linear for the completed invariant center by \cite[Lemma 7.8.4, \S7.14.1 and Theorem 3.7.7(ii)]{BD}. Thus the annihilator of the vacuum kills it and the two regular center actions coincide. This gives a regular arc-integrable module. The evaluation isomorphism follows from \cite[Theorems 6.2--3, \S8.8]{FG}. The equivalence there is exact, as is its inverse $N\mapsto\mathbb V\otimes_{\zreg}N$. In particular $\mathbb V$ is flat, also \cite[Proposition 2.3]{R}. All evaluation maps are natural, including for the coordinate actions.

We spell out why tensor compatibility here does not presuppose projectivity. For a fixed kernel, on ordinary Harish-Chandra modules in the heart its action has a uniform upper cohomological bound and commutes with sums in the underlying cohomology. Indeed \cite[(332), \S7.14.1]{BD} uses de Rham sections of the right kernel with the flat coefficient. Right de Rham chains occupy nonpositive degrees. A finite affine cover of the supporting Schubert variety bounds the positive degrees by the length of its alternating \v Cech resolution. The same cover works on all supporting thickenings, with filtered unions for the discrete modules, so the bound is independent of the coefficient. This argument concerns ordinary cohomology of the local convolution and says nothing about unbounded enhanced global sections.

Put $X_N=\mathbb V\otimes_{\zreg}N$. Present any $N$ by a free module with kernel $N_1$. For $i>0$ the long exact sequence gives
$H^i T_V X_N\simeq H^{i+1}T_V X_{N_1}$, since the free case is a sum of the vacuum calculation. Repeat past the upper bound. Thus $H^0T_V X_N$ is right exact in $N$ and by free presentations
\[
              H^0T_V X_N=(T_V\mathbb V)\otimes_{\zreg} N .
\]
Explicitly a vector of $N$ gives a map $\mathbb V\to X_N$. Applying $T_V$ gives the comparison, balanced by central linearity. For $N=M_W$ the local associator identifies the entire complex with $T_{V\otimes W}\mathbb V$ in degree zero. Taking multiplicities gives $M_V\otimes M_W\simeq M_{V\otimes W}$. On pure tensors the two maps for three labels are application of the functors to the successive maps out of the vacuum followed by composition. Their equality follows by the action associator. The unit is $\zreg$. This also proves naturality for the coordinate action by transport of those maps. Rigidity gives duals, hence finite projectivity. In this step the local Satake associator is an external input, independent of the global change of variables.
\end{proof}

\begin{prop}[Line ambiguity and its removal]\label{line}
For each irreducible $V$ one can identify $M_V$ with $E_V$ equivariantly for the origin-preserving lifted coordinate group and for $\Der O$, including infinitesimal translations. The proof determines an isomorphism up to a scalar.
\end{prop}
\begin{proof}
The internal algebra $V\otimes V^\vee$ has multiplication by contraction, and belongs to the neutral category. Lemma~\ref{mult} and the neutral tensor identification give an isomorphism of differential algebras
\[
           \End_{\zreg}(M_V)\simeq M_{V\otimes V^\vee}
                    \simeq \End_{\zreg}(E_V).
\]
This uses the algebra structure, not just the rank. Both products come from the same evaluation morphism. If an opposite convolution convention is chosen, it must be reversed on both sides. Regard $M_V$ as a left module over $\End(E_V)$ and put
\[
             L_V=\Hom_{\End(E_V)}(E_V,M_V).
\]
Locally matrix units exhibit evaluation $E_V\otimes L_V\to M_V$ as an isomorphism. Equality of the ranks of the endomorphism algebras implies that $L_V$ is a line. Group actions and Lie derivatives preserve this Hom, with the commutator rule on maps. Even if the intermediate tensor identifications were changed by the scalar choices of duality, the algebra calculation uses the unit and the corresponding evaluation together.

First check the finite group. We retain the full $\Aut_Z O$ convention of \cite[\S4.6.6]{BD}. A proof for the connected double cover of the positive coordinate group would only test the image of its kernel in $Z$. It would not determine the character on every component of the full extension. Write $\chi_V$ for the central character of $V_\mu=V$. The orbit $t^\mu$ lies in the class $\chi_V\in Z^\vee$ by \cite[\S4.5.9]{BD}. On that component the kernel element $z$ in $\Aut_Z O$ acts on $\lambda_{\rm loc}$ by $\chi_V(z)^{-1}$, by \cite[\S4.6.8, (235)]{BD}. It acts trivially on the underlying ordinary intersection module. Thus it acts by $\chi_V(z)$ on the twisted sections, and by the same character on $M_V$ because the vacuum generator is fixed. On $E_V$ the change of the theta lift by $z$ acts by $\chi_V(z)$ from the associated $G$-torsor. More explicitly the lift is obtained by twisting the distinguished oper lift by a central torsor, and on a right torsor $[qz,w]=[q,zw]$. Hence $Z$ acts trivially on $L_V$. Checking parity alone would miss a primitive cubic character for $H=\mathrm{PGL}_3$.

In a distinguished oper gauge the ring $\zreg$ is the polynomial ring on the jets $u_{jk}$ with rotation weights $d_j+k$, $k\ge0$, $d_j\ge2$, in the convention $L_n=-v^{n+1}\partial_v$ of \cite[\S3.5.6, (65)--(67)]{BD}. In particular its units are constants and it has no weight-one piece. A finite projective line over this ring is free: descend an idempotent and its rank-one condition to a finite polynomial subring (or specialize all unused variables to zero), then use triviality of the Picard group there. Choose a generator $e$. Each complex point of the origin-preserving coordinate group acts on $e$ by a scalar since units are constant. This gives an algebraic character: the action on a generator is algebraic at finite jet order and the reduced jet groups are detected by complex points. After removal of $Z$ the character factors through the linear coefficient since the higher jets are unipotent. Hence $L_ne=0$ for $n>0$ and $L_0e=ce$.

Write $L_{-1}e=ae$. The relation $[L_0,L_{-1}]=L_{-1}$ forces $L_0 a=a$, whence $a=0$. Now $[L_1,L_{-1}]=2L_0$ forces $c=0$. Consequently $e$ is invariant for the full pair. The choice of $e$ differs only by a nonzero constant. This last calculation needs a semisimple group: it would not exclude a weight-one jet for a torus.
\end{proof}

\subsection{From local to global convolution}\label{moving}
Write $\mathbb V_I$ for the product vacuum. By Lemma~\ref{mult} and Proposition~\ref{line}, on the coordinate torsor
\begin{equation}\label{eq:5}
             T_V\mathbb V\simeq\mathbb V\otimes_{\zreg} E_V .
\end{equation}
Take the same isomorphism on each occurrence of a label. For the product over disjoint disks the external tensor is a comparison for the entire coordinate pair. In particular it differentiates in each variable.

\begin{thm}[Free formula]\label{free}
In the classical convolution convention, \eqref{eq:3} holds for all finite-dimensional labels for the indicated simple groups with nontrivial center, and their disjoint external products, horizontally, equivariantly for constant old frame translations and compatibly with permutations of identical adjoint legs. The comparison intertwines the $R_A$-action obtained by applying the transform to the input action of Proposition~\ref{ward} with multiplication on the right of \eqref{eq:3}.
\end{thm}
\begin{proof}[Proof of the underlying comparison]
First compute localization before convolution.
The product vacuum is induced from the positive arcs with trivial coefficient. On a deep moving chart with congruence algebra $\mathfrak k_m$, the relative Chevalley model from \cite[(383)]{BD} has exterior factors from $\gfr/\mathfrak k_m$ and operator coefficients with $B$ and the induced module. This quotient is used in the associated algebroid sense. It need not be a Lie algebra. Filter by the number of complementary factors in both PBW words and exterior terms. The complement is
\[
 P=\bigoplus_i v_i^{-1}\mathfrak h[v_i^{-1}],\qquad \mathfrak h=\Lie H.
\]
In the associated graded, taking a complementary exterior factor to its vector field lowers that count, as do brackets between complementary terms. Multiplication by the corresponding PBW symbol preserves the count. The remaining vertical differential acts on the resulting Koszul complex. Filter by exterior vertical degree, finite at the chosen chart, to compute first the Koszul differential on $\Sym P\otimes\bigwedge P$. The homotopy $\sum e_i\wedge\partial_{e_i}$ anticommutes with the differential to give total degree. Every vector uses a finite sum. Only count zero survives. Exactness of filtered unions suffices, since the original filtration is increasing and starts at zero.

The count-zero inclusion is intrinsic. At a free congruence level the subalgebroid comes from $\mathfrak k/\mathfrak k_m$ and the inducing line from the vacuum vector. A change of complement affects only lower counts. Brackets with a vertical entry can preserve complementary count but then consume one vertical exterior entry, as does its action on PBW symbols. The leading differential for the second filtration is therefore precisely the Koszul differential just used. Every positive count quotient is acyclic, so the inclusion is a $D$-equivalence by finite induction and filtered union, with no uniform bound on the order of a section.

One must distinguish a free congruence level from freeness of the remaining finite jet group on its quotient. Write $D$ for the former scheme and $J=\mathcal K/K_m$ for the remaining group. Locally on the bounded open the base stack is $[D/J]$. The count-zero chains are the complex of relative forms for $D\to[D/J]$ tensored with the inducing line and shifted as in \cite[\S7.3.3, Example 7.14.9]{BD}. Indeed contraction into the relative top form takes the exterior chains of $\operatorname{Lie}J$ to these forms, with the bracket terms giving their relative differential. On differential induction the symbols are the moment functions of the infinitesimal $J$-action on $T^*D$. They need not be independent linear coordinates at each point. On the stratum with stabilizer dimension $j$ their common zero set has fiber dimension $\dim D-\dim J+j$. Goodness gives codimension at least $j$ for this stratum. The equations thus have the expected height and form a regular sequence in the smooth cotangent space. This is the symbol argument of Section 2 and gives concentration in degree zero. Refining a congruence level first adds a free smooth jet torsor. Its relative Spencer augmentation is the ordinary projection calculation in the new variables and composes by exterior interchange. These descriptions identify the inducing vector with the generator $1$ and are compatible on overlaps. A moving central word therefore acts by its gluing insertion. In degree zero the boundary of a one-chain identifies insertion of a mode on the vacuum with its action through the twisted transfer operator, with the inverse-translation sign of Section~\ref{chain}. Iteration moves the word one mode at a time, reversing the multiplication for the right action. Changes by positive modes at the right end vanish on the vacuum. Centrality gives an invariant result, so this computation on the inducing line identifies the operator on its generated module. This is an assertion about insertion. Its further factorization through global opers is a separate Ward calculation.

On a stack the final passage through an atlas uses the good-stack resolution of Section 2. In particular, with the twist restored and leg degrees normalized,
\begin{equation}\label{eq:6}
 \Delta(\mathbb V_I)=P_A\bo\Oa_Y,\qquad
 \z_I\longrightarrow R_A\otimes\Oa_Y\longrightarrow
             \underline{\End}_{M_A}(P_A\bo\Oa_Y).
\end{equation}
Here $\z_I$ denotes the external regular centers, the last endomorphisms are relative to $Y$, and the first arrow is Taylor evaluation. Indeed the vacuum generator is fixed by coordinate change and infinitesimal translations. The insertion just computed sends an invariant vector to the gluing word on this generator, exactly the map in Proposition~\ref{ward}. Disjoint insertions multiply because their lifted actions commute. This determines the action on all generators and their derivatives.

Apply Proposition~\ref{comp} to $\mathbb V_I$. The local computation in its target can be replaced by \eqref{eq:5} on each factor: the concentration in the ordinary heart gives the canonical truncation isomorphisms for Harish--Chandra complexes of \cite[\S\S7.6,7.14]{BD}. In the Cartan description the nonpositive contraction generators act trivially in degree zero after truncation, and the degree zero group and Lie actions are retained. The coordinate operators have degree zero and commute with the truncations. To justify the replacement even for the direct-sum resolution, filter localization increasingly by exterior degree as in \cite[(383)]{BD}. On a free level the graded comparison is the comparison of the coefficient complexes tensored with the exterior bundle and the same line, after passing to the associated bundles. Exactness can be tested after pulling these bundles back to frames. Differential induction of the graded comparison is exact by flatness in the operator factor. Finite filtration steps follow by cones and the union by exactness of filtered colimits. In particular this step does not require convergence of a product totalization. The product uses Künneth over the ground field. For a finite projective center coefficient localization carries the idempotent on a finite free sum to the same matrix evaluated by \eqref{eq:6}. In a relative frame for the coefficient the parameter derivative is the tensor derivative plus its connection matrix. The entries pass through \eqref{eq:6}, since the center action is horizontal, and the resulting matrices obey the same change-of-frame rule. In detail, let $\theta:\z_I\to R_A\otimes\Oa_Y$ denote the evaluation in \eqref{eq:6} in the chosen disk coordinates. For a parameter field $\partial$ the center derivative $\partial^{\z}$ includes motion of the origin. Horizontality in Proposition~\ref{ward} says $\partial\theta(c)=\theta(\partial^{\z}c)$ on each jet generator, hence on every polynomial. If $e$ is a local row of basis vectors with $\nabla_\partial e=eA_\partial$, replacing $e$ by $eB$ changes the matrix to
\[
        B^{-1}A_\partial B+B^{-1}\partial^{\z}B.
\]
Under $\theta$ the second term becomes $\theta(B)^{-1}\partial\theta(B)$ on the corresponding localization. One can work on principal opens of the center pulled back to the parameter space, since the identity extends through inversion by Leibniz. Equivalently a finite idempotent summand carries the projected derivative plus an endomorphism-valued one-form. Applying \eqref{eq:6} entrywise preserves both the projection and its derivative. This gives exactly the tensor of the universal connections in \eqref{eq:3}. It does not differentiate a chosen splitting as if it were constant.

\paragraph{The action on a finite support.}
In the ordinary realization apply Lemma~\ref{two} to the integrand of Proposition~\ref{comp}, after the vacuum calculation above. On the input side the smooth projection contributes the bundle input and the kernel on the inverse orbit, precisely the convention of \cite[\S5.2.4, (254) and its footnote]{BD}. On the output side the same supported module is pushed to the bundle chart. For example, on a smooth relative orbit of dimension $a$ the relative forms resolving the right canonical module enter as $\Omega^\bullet_{\rm rel}[a]$. Its degree-zero induced cohomology is the right canonical module. Equivalently the smooth exceptional inverse image along that projection has its perverse shift removed. We use the ordinary left connection on each retained leg, removing the shift of its exceptional unit on both sides. The unit orbit thus gives the external constant family. For a singular closure the same normalization is imposed on the open orbit and then extended by the IC construction on the vertical factor.

This identifies the classical output with the usual schematic action for the moving IC kernel, on the actual input under consideration. In particular no extension of a comparison known on holonomic bundle inputs to a free differential module by continuity is required. After conjugating back by the global line, the finite kernel has the relative critical twist. Both outputs are in one normalized degree by \eqref{eq:5}--\eqref{eq:6}. The construction before pushing was compatible with smooth changes, and the maps of the outputs glue by descent in the heart. We have compared neither arbitrary enhancements of the two localization functors nor their actions on an unbounded family of supports.

Old frame translations commute with all the gluing, preserve the volume and act trivially on the local calculation. For repeated factors use product covers from the same list on each copy in Section~\ref{common}. The incidence resolution is permuted with its parameters. The frame and differential totalizations use graded interchange, including the graded determinant convention of Lemma~\ref{family}. On cancelling the vertical resolutions one obtains the interchange on their degree-zero augmentations. Adjoint orbits are in the neutral component and have even dimension, so the Satake parity correction is trivial here. This gives precisely ordinary exchange on the adjoint connections. No exchange of coincident legs is needed in this proof.
\end{proof}

\subsection{Keeping the original operator action}
\begin{proof}[Proof of the linearity assertion of Theorem~\ref{free}]
We give the additional argument separately. It uses the algebra of jets as a differential algebra, as in \cite[\S\S5.4,7.9.7--8]{BD}. It suffices to use one moving disk in any nonempty disjoint configuration $Y$. Write $Z_Y$ for its regular center transported over $Y$ and $B_Y=R_A\otimes_\C\Oa_Y$ with the constant connection on $R_A$. The map
\[
                      \theta:Z_Y\longrightarrow B_Y
\]
of \eqref{eq:6} is a surjection of sheaves of differential algebras. Here is the finite bound in this assertion. Put $L_i=K_C^{d_i}(d_i A)$ and choose $N>\max_i\deg L_i$. The kernel at $y$ of the evaluation to jets of orders $0,\ldots,N-1$ is $H^0(C,L_i(-Ny))=0$ on every summand. The map of vector bundles therefore has locally a left inverse by an invertible minor. The oper space is affine over these summands. Subtract the chosen reference oper and use the same gauge on the disk. Differences of projective connections are quadratic differentials, and in the remaining Drinfeld--Sokolov coordinates the other differences give the indicated higher differentials. Equivalently one first undoes the invertible triangular jet changes. Dualizing the split injection gives all affine coordinates of the global space locally as functions of the jets. Pull back by the selected leg. This proves surjectivity on algebras. Horizontality follows from Proposition~\ref{ward}. The local choice of inverse minor need not be horizontal.

The issue is which action is carried by \eqref{eq:3}. On the coordinate torsor take the single arrow
\[
         \mu:\zreg\otimes_\C\mathbb V_I\longrightarrow\mathbb V_I,
                \qquad c\otimes v\longmapsto cv ,
\]
using the indicated disk and trivial loop action on the first factor. It is equivariant for the coordinate pair by the commutator action on endomorphisms. This includes the translation derivation. The first factor satisfies the coefficient conditions of Section~\ref{matching}, since a polynomial involves finitely many jets and positive coordinate changes on each such expression are algebraic at finite order. The multiplication arrow is horizontal even though multiplication by a chosen jet generator usually is not.

Put $P_Y=P_A\bo\Oa_Y$ and denote the comparison just constructed by $\beta:\HH_{\mathcal A}P_Y\to P_Y\otimes_{B_Y}E_Y$, where $E_Y$ is the product of evaluation bundles over $B_Y$. Under \eqref{eq:6}, $\Delta(\mu)$ is the action $m:Z_Y\otimes P_Y\to P_Y$ through $\theta$. By the varying-coefficient calculation, naturality for $\mu$ gives
\[
 \beta\,\HH_{\mathcal A}(m)\,\mathrm{pr}
       =m_{\mathrm{out}}(1\otimes\beta)
       \quad\text{on } Z_Y\otimes_{\Oa_Y}\HH_{\mathcal A}P_Y ,
\]
where $\mathrm{pr}$ moves the coefficient inside the transform. To identify $m_{\mathrm{out}}$, first work on local convolution. Each $c$ lifts to the completed invariant center by \cite[\S\S2.9,3.7]{BD}. Convolution of its action on the vacuum is its action on the output by \cite[Lemma 7.8.4, \S7.14.1]{BD}. In the frame calculation the same statement follows by conjugating the inserted operator by the loop, which fixes the completed central element. The annihilator of the vacuum therefore acts by zero. Evaluation in Lemma~\ref{mult} is linear for this action, hence under \eqref{eq:5} it is multiplication on the vacuum factor of the balanced tensor product. The truncation maps are natural and the idempotents defining the projective coefficient commute with this multiplication. After localization \eqref{eq:6} gives exactly multiplication through $\theta$ on the output. This proves the square for the original action.

Both arrows in the square factor through $B_Y\otimes_{\Oa_Y}\HH_{\mathcal A}P_Y$. On the input this follows by factoring $m$ first and using naturality of the projection formula for $\theta$. For the constant coefficient $B_Y$ the resulting map on $r\otimes v$ applies the transform of the original operator $r$ to $v$. Since the two transforms are in the normalized heart, ordinary right exactness of tensor and the above surjection allow cancellation of $\theta\otimes1$ on charts. This proves $R_A$-linearity without choosing simultaneous horizontal lifts of the global generators. It makes no assertion of linearity for arbitrary elements of $\End(P_A)$.
\end{proof}

\paragraph{Why multiplication is tested as a single map.}
For a polynomial $a+bx$ in a local model, take the two jet coordinates $c_0=a+by$ and $c_1=b$. Their derivatives are $c_1$ and zero. The operator for $a$ is obtained from $c_0-yc_1$, whose derivative vanishes only after differentiating the coefficient $y$ too. Asking for a horizontal endomorphism for each fixed jet would impose a false condition. Conversely an abstract isomorphism of two transforms need not be linear. Even on the regular module of $\C[t]/t^2$, interchanging $1$ and $t$ does not commute with multiplication by $t$.

\paragraph{Specialization.}
For $P_{A,z}=P_A\otimes^L_{R_A} k(z)$ the preceding result gives, in particular,
\[
          \HH_V(P_{A,z})\simeq P_{A,z}\bo\mathcal V(a_z)
                         \quad (z\in(\Spec R_A)(\C)).
\]
Indeed use the finite Koszul resolution in affine oper coordinates. The transformed copies of the free object lie in the heart, so the transformed bounded diagram is determined by its arrows there. More explicitly the mapping spaces between those objects have no positive homotopy groups, and the total cofiber of the commuting cube computes the specialization. The transform preserves those finite cofibers. On the right $E_Y$ is locally finite projective over $B_Y$, so ordinary tensor with it preserves the Koszul calculation. Nonvanishing and concentration are Theorem~\ref{nonv}. This gives the individual identities and the stated disjoint products. We do not claim all fusion coherences for an enhanced eigenobject, or holonomicity of the specialization.

\subsection{From the free calculation to induced modules}
\begin{prop}\label{induced}
Use the comparison of Theorem~\ref{free}. If $A=S\amalg T$, $S\ne\varnothing$, and $D$ is an algebraic representation of $H^T$, put
\[
 P(D)=\ind^l_{\rm crit}(\mathcal P_T\times^{H^T}D)
             \quad\text{on } M_S,
\]
where $\mathcal P_T$ is the torsor of frames at $T$. Then on the disjoint configuration in $W_A$ the identity is
\begin{equation}\label{eq:7}
          \HH_{V_1,\ldots,V_j}P(D)
          \simeq P(D)\otimes_{R_A}
             \left(\mathcal V_1(a_A)\bo_{R_A}\cdots
                           \bo_{R_A}\mathcal V_j(a_A)\right).
\end{equation}
\end{prop}
\begin{proof}
Let $q:M_A\to M_S$ forget the extra frames. Over $W_A$ their transport makes both Hecke squares Cartesian. Schematic base change and composition commute $q_{*,\DR}$ with the moving transforms. By the transfer formula, in right induction notation the direct image of induction is induction of $Rq_*$ on the inducing sheaf. Indeed tensoring the free differential factor with the transfer bimodule cancels that factor and projection formula gives the assertion. In left notation there is also a relative canonical line, trivialized by a bi-invariant volume on $H^T$, and a common convention shift. The map is affine. We obtain induction from $q_*\Oa$ with its ordinary rational action by translations. All operations commute with these translations, including the center and the free comparison. Peter--Weyl gives the stated multiplicity modules, using a dual representation for the multiplicity if needed. One can take the multiplicities in the normalized heart. The direct sum on the left is the sum of the transforms of the induced summands and the right side is concentrated in a single degree. Equivariance for constant translations already respects the isotypic splitting of these rational sums. No equivariant D-module descent along the reductive group has been used. For the linear version apply $q_{*,\DR}$ to each operator square before taking the indicated multiplicities. The operators commute with frame translations, so this gives precisely the induced action on the input multiplicity and its transform on the left of \eqref{eq:7}.
\end{proof}

This is an extension for the evaluation-induced generators sufficient on the fully framed stack. It does not assert a formula for every twisted Verma module on a different stack. The replacement works because old evaluation fibers are trivialized, and the map forgetting all frames is affine.
\section{Interior kernels and finite tests}
Put $\M=M_S$, $U=W_S$, and let $B$ denote the adjoint representation of $G$. We give details on preservation because the free differential modules are generally far from holonomic. A geometric complex here means a locally bounded regular holonomic complex whose simple factors on strata are of geometric origin in the sense of \cite[Definition 2.9]{LS}. We use schematic six-operation stability as in \cite[Proposition 5.1.7.1]{F}. A finite root twist can be tested in local root trivializations. The global theta choice also allows ordinary bundle D-modules.

\paragraph{Classical sufficiency.}
In the ordinary realization use the shifted constant kernel on each minuscule flag and the intermediate extension on the adjoint Schubert variety. These are geometric by the ordinary intersection-complex construction. Each fixed-point tensor decomposition used below holds over the moving curve: in coordinates use the constant convolution diagram, with the same projector on each fiber. The maps of perverse kernels are horizontal since the underlying diagram is constant and the coordinate and arc groups are connected. More precisely the pulled back maps agree on their product with each of these groups by smooth perverse pullback and connected fibers (check on finite jets on bounded reduced supports). Descent and the unit and dual retractions follow. Proper pushforward of the corresponding flag chains computes their actions. In particular no comparison with enhanced Satake is needed for Sections~\ref{collisions}--\ref{varieties}.

\subsection{Identifying the naive normalization}
We check the naive notation of \eqref{eq:3} separately. Normalize both constructions by the same theta characteristic. The following calculation takes place on individual or ordered kernels, with the critical gerbe retained for symmetric operations.
Here is a check of the root and its direction. Label the ends by $1,2$, with $2$ the output, and write $D_i$ for the two adjoint lattices. In the convention of \cite[(10.5)--(10.6)]{II} the Tate line is $\det(D_1/L_0)\det(D_2/L_0)^{-1}$ for a common deep lattice $L_0$. Its inverse is the output over input determinant of cohomology. The local root on the Grassmannian in output frames has weight $-1$ and the torsor line of lifts has weight $+1$. If $g$ takes framed input $x$ to output $gx$, sending a lift to its action $\Lambda_x\to\Lambda_{gx}$ identifies the latter torsor line with the output over input Pfaffian by \cite[\S\S4.4.10--13, 4.6.4--5]{BD}. Its dual has the opposite direction. We check the potential sign in using this isomorphism of lines as an isomorphism of roots. On the unmarked moving correspondence with one bounded Schubert closure, compare the square with the specified relative determinant identification. Their ratio is a unit there. It descends to the output bundle times $C$, since after choosing frames the fiber is a reduced connected projective Schubert variety and has only constant functions. It is locally constant by completeness of $C$ and \cite[Lemma in \S4.4.13]{BD} for the bundle factor (or pull back to positive jet level there). Thus we can rescale by a complex square root on each component. This gives an actual root identification on the reduced correspondence, sufficient for crystals. It pulls back when the old frames are added. There is no assertion that arbitrary rescalings give a symmetric factorization splitting. On ordered words we use the tensor of the individual identifications and cancel the intermediate global lines. We use the theta root of \cite[Remarks 1.1.4, 1.1.7, 9.1.6]{II} with the same $\kappa$ on both sides. Its factorization grading on a component $\mu$ is $\langle 2\rho,\mu\rangle\bmod 2$ in automorphic notation. Only exchange of neutral components will be used.

Here is why the only possible remaining coefficient is a finite line. In the framed moving Grassmannian, act on the unit section pushed forward from the curve by the normalized minuscule object of \cite[\S\S1.5--1.7]{II}. As a functor from curve D-modules this preserves compacts. Its right adjoint is action by the dual followed by exceptional pullback at the section, both continuous. Thus the kernel is bounded coherent on a finite stage, since compact objects on the ind-scheme are retracts of finite constructions from stage compacts. Its exceptional curve fibers are the fixed Satake kernels by base change of the factorization module action to a point. To see this, tensor the $\D(C)$-linear adjunction $i_{x,*}\dashv i_x^!$ on the base with the framed category over $\D(C)$. The unit remains invertible. Its projector is tensor by the point delta, hence by schematic base change and projection formula is $j_*j^!$ on the framed space, where $j$ is the inclusion of its fiber. Kashiwara therefore identifies its range with that fiber category. The functor is linear over the curve and its action on this range is the point action by the crystal structure. On the representation input this is specialization of the constant label \cite[\S\S B.11.6--8]{II}. Example 1.7.4 there identifies the resulting object with the IC of the matched orbit. This uses specialization of the action on the unit and avoids commuting general equivariantization with a fiber functor.

The kernel is supported on the closed minuscule orbit. Indeed on the complement its exceptional point fibers vanish. A bounded coherent D-complex on a finite type scheme is detected at closed points. Embed affine charts into affine space and use Kashiwara. The exceptional slices are cones of coordinate minus scalar up to shift by the transfer resolution. The countability argument of Lemma~\ref{count} below with empty list proves detection. On the orbit split by the local Pfaffian. On the big cell of the flag family, constant $H$-equivariance and a section of $H\to H/P_\lambda$ identify the result with an external product of a curve complex $L$ with the shifted constant coefficient. Coordinate changes fix the coweight point and commute with constant $H$. The same description works on translated cells. Equivariance along the connected stabilizer contributes no extra rank-one character after the root is removed.

Tensoring by $L$ on the curve preserves compacts. Indeed the preceding functor followed by restriction to the big cell is this tensor followed by external product with the constant on affine space. The latter embedding is continuous and fully faithful by de Rham cohomology of affine space, so reflects compactness. Removing closed pushforward has the same property, and restriction to the big cell preserves compacts by continuity of open direct image. Apply the tensor functor to the free differential module of the curve. In ordinary left notation the result is induced from the underlying $\Oa$-complex of $L$, by the diagonal Leibniz rule. Coherence of the induced cohomology forces finite generation over $\Oa$ before induction. Locally write differential generators as finite sums of pure tensors and use right faithful flatness of differential operators over functions on the quotient by the second factors. Thus $L$ is a bounded complex of coherent modules with connection, and the fiber calculation makes it a shifted line.

The same argument applies to the family before the old levels are chosen. In the Pfaffian splitting $L$ is therefore defined on the complete $C$. On a frame change the two pullbacks of the normalized constant flag kernel have the canonical descent isomorphism. Any difference is a horizontal automorphism of a shifted line, locally constant and equal to one at the identity. Connectedness of the positive loops gives uniqueness, checked on smooth finite jet charts or by passing to their union of forms. This proves that $L$ gives exactly the ratio of the two moving actions for every old level.

Set $d=\dim V$. Relative monoidality and $\det V=1$ give a unit retract in $d$ successive copies of the naive kernel at one moving point. Remove $L$ in every factor. On the unit section the resulting convolution contains $L^{-d}$ up to shift. On a nonempty Zariski open with an étale parameter the disk coordinate identifies the ordered flag chain and its return-to-unit subspace with constant families. To check cancellation, pull the local chain back using the trivial output bundle with its canonical frame and retain the total modification, as in the Cartesian squares (10.2) of \cite{II}. The local chain is recovered by gluing backwards, and the unit is the return to the same bundle with the specified identity away from the disk. The tensor of the preceding root identifications telescopes there. Any choices of constant square roots differ by locally constant signs, with both ends of every leg in fixed components. In particular no variable double cover remains. Proper base change gives a constant complex on this open (equivalently use duality for the exceptional restriction). Thus $L^d$ is trivial there, hence on $C$ by surjectivity on fundamental groups. This still allows a nontrivial torsion line.

\begin{lem}[Highest weight test]\label{top}
For the matched pinned oper and label convention $L$ is trivial as a connection.
\end{lem}
\begin{proof}
\emph{Which localization is used.}
Compare both actions on $P_\varnothing$ on the unmarked stack. For the classical calculation use Theorem~\ref{free} without old frames. Formula \eqref{eq:6} in this case needs just ordinary regular disk insertions. For the modern calculation use the following three inputs from \cite{II}, keeping its $G$ on the automorphic side equal to our $H$.
\begin{enumerate}
\item Theorem 5.2.5 and Remark 5.2.6 identify the naive transform of the vacuum with the regular-oper evaluation module applied to the vacuum, compatibly with factorization.
\item Equation (10.21) identifies localization of the vacuum with $P_\varnothing$ times the unit on Ran.
\item Sections 10.3.5 and 10.3.13 concern $\Loc_{\rm Ran}$, with output on bundles \emph{times} Ran, and give compatibility with the spherical action. Use this functor before the final !-pushforward in Section 10.3.5. We make no extension of Section 10.3.14 to moving legs at a finite stationary level.
\end{enumerate}

\emph{Why the comparison retains the leg.}
Write $\mathcal R=\D(\operatorname{Ran})$. With the !-tensor convention this is quasi-coherent sheaves on the de Rham Ran prestack. The functor in the third input is a morphism of crystals by \cite[\S\S11.1.1, 11.1.7]{II}. Its action comparison is balanced over $\mathcal R$: scalars act through the tensor unit in the spherical category and both action functors are maps over the base. More explicitly the module constraint for a scalar times the spherical unit is the scalar constraint of localization, by the relative adjunction of Sections 10.2.5--6 and 10.3.5. Applying the module associativity diagram with this scalar as one factor gives linearity of the constraint with the other factor arbitrary. Ran is 1-affine by \cite[Lemma B.8.15]{II}. Thus the comparison of these module functors passes to the singleton by extension of scalars along $\mathcal R\to\D(C)$. This is evaluation of the sheaves of categories, by the definition of 1-affineness, and uses the relative tensor product for the action. In particular the resulting action is the one on the singleton, including the connection. One need not recover a morphism from its collection of evaluations on closed disks.

\emph{Forgetting the base connection.}
Now pull the comparison along $C\to C_{\DR}$. In the left normalization this is extension along $\D(C)\to\QC(C)$, by \cite[\S\S B.8.2, B.8.6--7]{II}. The target is the bundle category tensored with $\QC(C)$. We need a description only of the \emph{source} of the composite of (5.3) of \cite{II} with localization. Section B.10.5 there defines this source on a test scheme by modules over the evaluated commutative algebra in quasi-coherent sheaves. It is therefore the category of ordinary regular-oper modules on this test. By Sections 3.1.1--5 there, the evaluation bundle after this pullback is induced from the fixed underlying oper Borel bundle on $C$. Its torus is $2\rho^\vee(\kappa)$. Thus, writing $\mathcal Z_C$ for the evaluated center, the input is $\mathcal Z_C\otimes_{\Oa_C} V_{\rm op}$ for a bundle $V_{\rm op}$ on $C$. Balancing and the vacuum value give
\[
 (\Loc\circ(-\otimes_{\mathcal Z_C}\mathbb V))_C
       (\mathcal Z_C\otimes_{\Oa_C} V_{\rm op})
          \simeq P_\varnothing\bo V_{\rm op}.
\]
Here the subscript means the preceding pullback of the composite. This step requires neither a description of all base-changed Kac--Moody modules nor the existence of horizontal highest weight subbundles.

For highest weight $\gamma$ put $m=\langle 2\rho^\vee,\gamma\rangle$. The oper Borel filtration in decreasing principal weights has first term $\kappa^m$ of multiplicity one, with remaining graded terms sums of $\kappa^k$ for $k<m$. Indeed positive roots raise the principal weight. On the classical side \eqref{eq:5}--\eqref{eq:6} give the same graded pieces after pullback, as the oper has the same torus reduction. Opposition preserves $m$ and the principal weight multiset. These are actual filtrations since their graded objects are in a single normalized degree. This comparison does not require matching two actions of global central operators.

Pull back to a smooth affine bundle chart where the free object is nonzero. Forget differentiation in the bundle direction and take affine sections in that direction. The ratio of the transforms is $L$, so we have two filtrations of isomorphic sheaves on $C$, with pieces $W\otimes\kappa^k$ and $W\otimes\kappa^k\otimes L$, respectively, for a nonzero vector space $W$. Tensor by $\kappa^{-m}$. All lower pieces have negative degree in the line factor since $h\ge2$ and $\deg L=0$. Sections commute with arbitrary sums on the quasi-compact separated curve. The top subobject on the first side gives nonzero sections. The lower pieces on the second have none, so $H^0(C,L)\ne0$. Hence $L$ is trivial as a bundle. In such a trivialization the connection is $\mathrm d+\alpha$. The horizontal trivialization of $L^{\otimes d}$ proved above is a nowhere vanishing regular function, constant by properness. Hence $d\cdot\alpha=0$ and $L$ is trivial as a connection.
\end{proof}

The adjoint follows by taking the adjoint summand of the minuscule and dual convolution. The same argument applies to each simple summand of any word in the minuscule labels and their duals. Indeed in coordinates the stripped chain gives a constant family of perverse convolutions in the ordered splitting. A splitting on the curve acts by a constant idempotent in its finite endomorphism space, since it is a horizontal map. For a repeated summand its image is still the constant simple selected at a point. These identifications descend by the same connected-group argument and give ordinary exchange on disjoint adjoint legs. This proves the requested plain \eqref{eq:3} also in the naive notation, subject to the stated normalization of the external moving theorems. In particular, the highest weight test is independent of the extraction below.

\paragraph{Permutations.}
For the adjoint legs we use the permutation maps on the retained convolution kernels, before applying them to an input. They can also be recognized by intermediate extension. In a disk frame the convolution maps at fixed coincident points are stratified semismall \cite[\S4]{MV}. For a partition into $k<j$ distinct legs the product of the corresponding estimates has $j-k$ extra codimensions from the base. Thus the global convolution is small off the disjoint locus in the sense of \cite[\S5]{MV}, giving the intermediate extension of the disjoint product there. This calculation is smooth local in the bundle frame. The exchange on disjoint factors extends and satisfies the permutation relations by uniqueness. The adjoint lies in the neutral component, so the parity warning in \cite[\S1.1, fn.~7]{II} adds no sign. We do not infer equality of arbitrary derived natural transformations from agreement on the disjoint open.

\section{Removing collisions on induced modules}\label{collisions}
Work on a smooth affine chart $V$ and a smooth parameter variety $Y$. Use ordinary left modules on the chart, with any common normalization shifts removed. Set
\[
 \mathcal R=\D_{V\times Y/Y},\qquad
 \mathcal D=\D_{V\times Y}.
\]
We call a $\mathcal D$-module relatively coherent here if it is coherent over $\mathcal R$. In particular the derivations in $Y$ act, but are not used in finite generation. A twist from $V$ is harmless.

\begin{lemma}[Extension of horizontal maps]\label{pole}
Restriction away from a union of smooth divisors in $Y$ is fully faithful on relatively coherent modules. A bounded complex with relatively coherent cohomology which is concentrated in one degree off those divisors is concentrated in that degree everywhere.
\end{lemma}
\begin{proof}
First remove one divisor $t=0$ in an étale coordinate system. The $t$-power torsion of any such module is an $\mathcal R$-submodule, locally killed by a fixed $t^m$ by noetherianity. It is stable under $\partial_t$ since $t^{m+1}\partial_t v=0$ when $t^m v=0$. Differentiating $t^m v=0$ now lowers the uniform exponent. Thus there is no torsion.

For a horizontal map $f:M[t^{-1}]\to N[t^{-1}]$, finite generation over $\mathcal R$ gives $t^m f(M)\subset N$ locally, since $t$ is central in $\mathcal R$. If $m>0$, then
\[
 m t^{m-1}f(v)=\partial_t(t^m f(v))-t^m f(\partial_t v)\in N.
\]
Descend to $m=0$. Uniqueness and horizontality follow from the absence of torsion in $N$. Restore several divisors one by one in the open where the others are absent. No normal crossings hypothesis is needed. The last assertion follows on cohomology. This proves a statement about maps in the heart, with no assertion of derived full faithfulness.
\end{proof}

\begin{lemma}[Bounded modifications]\label{rel}
Let $P$ be a locally coherent twisted D-module, or a bounded complex of these, on $\M$. The ordered moving transforms on $Y=U^m$ have relatively coherent cohomology on smooth finite type bundle charts for minuscule labels and their tensor retracts, provided the normalized minuscule kernels are shifted smooth finite lines in local root trivializations.
\end{lemma}
\begin{proof}
For one step the two projections to $\M\times U$ with the parameter retained are representable smooth proper flag fibrations. Start with the constant family of $P$ in the parameter. Smooth inverse image preserves relative coherence by the local smooth-coordinate description, and tensor by a flat line has the same property. Proper relative direct image preserves relative coherence. Concretely, use a good order filtration on the relative transfer complex. Its symbol complex is coherent on the cotangent correspondence over $Y$, and projection to the target relative cotangent bundle is proper on that correspondence, by base change of the proper bundle map. For clarity, the filtration here can be taken globally over an affine target chart. The flag projection is projective, so choose a coherent sheaf of generators by extending generators on a finite affine cover and summing. Apply the order filtration to these generators. In the associated graded transfer calculation the relative Spencer symbol complex computes the derived restriction to the pullback of the target cotangent bundle. Thus its cohomologies are coherent there, with proper projection to the target cotangent bundle. Coherent proper image and the finite range of the Spencer and covering degrees give finite graded modules on the affine cotangent chart. The associated graded of each filtered cohomology is a subquotient of this finite page. Indeed represent a filtered class by a cycle, take its leading term and divide out the leading terms of all boundaries, allowing primitives of any finite order. This procedure is legitimate in the finite alternating affine cover complex, whose filtration is exhaustive and uniformly bounded below. Noetherianity and lifting finite generators down the order filtration give relative coherence. Relative direct image here is the underlying relative module of absolute direct image with the parameter retained, by the relative de Rham description. These checks are smooth local on the target. The source over a finite type chart is quasi-compact, so only finitely many source charts are needed. Repeat with previous parameters retained. For tensor labels over a common point do the successive modifications over this same parameter from the start. Take retracts by relative Satake monoidality. In particular $B$ is a summand of $T^\vee\otimes T$ for any nontrivial minuscule $T$ by the injective differential.
\end{proof}
\section{Detecting a category in fibers}
\begin{lemma}\label{count}
Let $X$ be smooth affine and let $\mathcal T$ be a finite list of flat bundles on $X$. Write $\mathcal L$ for their localizing span in $\D(X)$, the category of all D-module complexes. Let $R$ be a finite type commutative complex algebra and $K$ an $R$-linear object of $\D(X)$ with countable-dimensional cohomologies of the underlying complex of vector spaces. If every derived closed fiber belongs to $\mathcal L$, so does $K$ after forgetting $R$.
\end{lemma}
\begin{proof}
Let $D$ be the direct sum of the list, $\Lambda=\operatorname{RHom}(D,D)$, and form
\[
 \Pi K=\operatorname{cofib}\left(
 \operatorname{RHom}(D,K)\otimes^{\mathbb L}_{\Lambda}D\longrightarrow K\right)
\]
with sides of the modules chosen by composition. The evaluation source belongs to $\mathcal L$. The cone vanishes on $D$ and hence on $\mathcal L$ by compactness and continuity. Thus $\Pi$ has kernel exactly $\mathcal L$. It commutes with extension of scalars by the bar formula. Flat bundles have finite resolutions by finitely generated projective differential modules via the Spencer complex on an affine. Consequently the two Hom complexes and the two-sided bar construction have countable-dimensional cohomologies. For the latter use its countable skeletal filtration, finite tensor powers over $\C$, and exactness of filtered colimits.

Present $R$ as a quotient of a polynomial ring $A$ on $q$ variables. If an $R$-complex $N$ has zero derived closed fibers, so does its restriction to $A$. Indeed $(k(c)\otimes_A^{\mathbb L}R)\otimes_R^{\mathbb L}N$ vanishes by the finite Koszul filtration on \emph{cohomology} of the first factor, whose cohomologies are sums of the residue at $c$, or zero off the closed subscheme. For polynomial rings successively take cones of $t_i-c_i$. If every full cone vanishes, induction on $q$ shows that $t_1-c$ acts invertibly on all cohomologies for every $c\in\C$. A nonzero such space contains a copy of $\C(t_1)$, contradicting countability by linear independence of the simple reciprocals. Apply this to $\Pi K$.
\end{proof}

\noindent
This use of countability permits non-holonomic intermediate objects. Without it, $\C(t)$ on the affine line is invisible to all closed derived fibers. Merely knowing that the original fibers belong to a thick category would not by itself control integration over a varying parameter.
\begin{lemma}[A coefficient forced to extend]\label{force}
Let $Y$ be a smooth curve, $t$ a uniformizer at $y$, $V$ smooth affine, and $D_V$ its ring of differential operators. Suppose a relatively coherent module near $y$ restricts on the deleted curve to $M\boxtimes K$, with $M\ne0$ a finitely generated $D_V$-module and $K$ a finite rank connection. Then $K$ extends nonsingularly at $y$.
\end{lemma}
\begin{proof}
Work over the local ring $O$ at $y$ with fraction field $K_0$ and choose an étale coordinate shrinking the neighborhood. By torsion freeness the module embeds in $M\otimes_\C K_\eta$, where $K_\eta$ is the generic fiber over $K_0$. Choose an $O$-lattice $L$ in $K_\eta$. Images of finitely many $D_V\otimes O$ generators lie in $M\otimes t^{-c}L$ for some $c$. This bounds the image of the whole module, since $D_V$ acts only on $M$. Choose a complex linear functional on $M$ nonzero on some vector. Its image on the module is an $O$-submodule of $t^{-c}L$ spanning $K_\eta$ after inverting $t$. It is stable under the connection because the functional is constant. It is a finite free lattice. Glue to $K$ on the complement. Uniqueness follows from Lemma~\ref{pole} with $V$ a point.
\end{proof}

\section{Extraction on the full curve}\label{extraction}
Let $e:\pi_1(U)\to G$ be dense and $E=B_e$ geometric. Shrink $U$ before making any of the following choices, so that its adjoint connection has an oper structure. Indeed apply \cite[Corollary 1.1]{Ar} over $\C(C)$ to the adjoint group, using irreducibility. The connection is regular singular by regular Riemann--Hilbert \cite{RH}, and the resulting meromorphic oper is regular singular even at newly deleted points by \cite[Proposition 1]{CK}. The normalized lift realizes the adjoint connection, enough for our application. Use the enlarged $S$ from now on. Set
\[
 d=(2h-2+|S|)b^2,\qquad n=d+1,\qquad
 L_c=R\Gamma_{\DR}(U,E^\vee\otimes B_c).
\]
For any regular singular $G$-system $c$ on $U$,
\begin{equation}\label{eq:8}
        \Sym^n L_c\ne0\quad\Longleftrightarrow\quad B_c\simeq E .
\end{equation}
Indeed $H^0$ is zero or one-dimensional by simplicity of $E$ and equality of ranks, $H^1$ has dimension $d+\dim H^0$ by Euler characteristic, and higher groups vanish by affineness. Odd variables anticommute. At coincidence the tensor of the identity survives. In that case the adjoint intertwiner normalizes the adjoint image of $G$, since the conjugated dense image has closure of full dimension in that connected group. Hence $c$ is conjugate to $\chi\sigma(e)$ for a pinned automorphism $\sigma$ and a character $\chi:\pi_1(U)\to Z(G)$. This gives a finite list, allowing arbitrary peripheral characters.

Let $\Av$ apply $n$ ordered adjoint transforms, tensor externally by $n$ copies of $E^\vee$, integrate by ordinary de Rham direct image over $U^n$, and take the symmetric summand. The shifts are chosen to give ordinary cohomology in \eqref{eq:8}. In the ordinary left convention on a smooth curve the uncorrected differential direct image of a connection is its de Rham complex shifted by $[1]$. Use the unshifted complex of forms in degrees $0,1$ for each leg, equivalently undo that shift separately before permuting the integration factors. On the product the exchange of forms of degrees $i,j$ then carries $(-1)^{ij}$. In particular an odd class has zero symmetric square. A uniform shift of the final answer alone would not specify the required permutation action. Retain all legs until integration. Take one nontrivial minuscule representation $T_i$ for each nonzero class in the weight lattice modulo roots. Such representatives exist by minimizing norm in the class, making the representative dominant and observing that coroot pairing at least two permits subtraction of the root to lower the norm. Each kernel is central and these characters together separate the center. Thus the sum is faithful. Put $X=U^l$ for this list of length $l$.

\begin{thm}\label{extract}
Every algebraic representation of $e$ is geometric. The only applications of Theorem~\ref{free} are to the $n$ adjoint legs, those legs followed by $T_1,\dots,T_l$, and the individual $T_i$, for all $A\supseteq S$.
\end{thm}
\begin{proof}
We use several steps to allow nonproper integration and avoid an assumption of perfect cohomology in a family with varying exponents.

\paragraph{Nonzero average.}
Take $A=S$. The ordinary comparison on disjoint points extends to all of $U^n$ by Lemmas~\ref{pole} and \ref{rel}. Indeed the coefficient tensor is relatively coherent. Locally it is a projective summand of a finite sum of copies of $P_S$ with leg functions, since the coefficient is finite projective on the product with $\Spec R_S$. The transform is concentrated in the same normalized degree by the torsion argument. The permutation maps agree everywhere by the heart assertion. The action on the transform is the transform of the input action, by Theorem~\ref{free} off the diagonals and uniqueness in Lemma~\ref{pole} on them. Now specialize the integrated right-hand side at the oper chosen above. This is a finite Koszul operation, commuting with integration and the projector. The result is
\[
          (P_S\otimes^L_{R_S}k(z))\otimes\Sym^n L_{a_z}\ne0
\]
by \eqref{eq:2} and \eqref{eq:8}. Thus $\Av(P_S)\ne0$. It may fail to be coherent after integration. It has countable-dimensional cohomology on each smooth affine chart, since all inputs there use countably many generators, a finite number of transfer steps on finite type spaces and ordinary de Rham cohomology on affine curves. Alternatively use the displayed family before specialization. Closed-point detection by the cone argument of Lemma~\ref{count} gives a bundle point $Q$ with $Q^!\Av(P_S)\ne0$. More precisely, apply the vanishing test in that proof to the underlying complex over the coordinate ring of a smooth affine atlas chart where it is nonzero. At a smooth closed point the derived residue tensor computes the exceptional slice up to shift by the transfer resolution. The composite point map to the stack gives the stated costalk.

\paragraph{A geometric input.}
A bounded chain ending at the fixed bundle $Q$ has initial bundle in some quasi-compact open $V\subset\M$. Use the global modification space with total modification retained, with the final bundle identified with $Q$. It is schematic over the leg space on bounded supports, by the framed Grassmannian description. Its map $f$ to $V$ is schematic quasi-compact by the affine diagonal. Use the ordered convolution kernel on it, including coefficients. Permutations act on this kernel before any input is evaluated, so take the symmetric retract $B_0$ there. Denote the structure map by $p$. The row functor on $V$ is
\[
 N\longmapsto p_{*,\DR}(B_0\otimes^! f^!N)
      =\Gamma_{\rm ren,\DR}(V,J\otimes^!N),\qquad J=f_{*,\DR}B_0 .
\]
For the equality use composition and projection formula for renormalized image, which agrees with usual direct image for schematic quasi-compact maps \cite[\S\S7.7,9.3]{DG}. The input twist on $J$ is dual to the bundle twist. In particular $J\ne0$. It is locally bounded holonomic geometric by the kernel calculation and schematic pushforward on charts. Take $P$ with $P^!J\ne0$. The point input $N=P_{*,\DR}\C$ in a point trivialization is geometric on charts by schematic base change. The same projection formula gives $Q^!\Av(N)=P^!J$ up to the fixed normalization. This uses neither properness of the stack point nor generation by point objects.

\paragraph{A single list of possible constituents.}
Apply all $T_i$ in independent legs to $\Av(N)$. The outcome is nonzero since specialization at any fixed leg gives a functor with identity a retract after the dual transform. Choose $Q'$ detecting this nonzero geometric complex in the bundle direction. With $X$ retained write
\[
 \Phi(N')=(Q'\times\id_X)^!\HH_{T_1,\ldots,T_l}(\Av(N')),
 \qquad
 D_c=(T_1)_c\bo\cdots\bo(T_l)_c.
\]
Let $\mathcal L\subset\D(X)$ be the localizing subcategory generated by the $D_c$ for $c=\chi\sigma(e)$. They are simple by density on the separate factors. The functor $\Phi$ depends only on restriction to a quasi-compact source open and is continuous by the schematic bounded correspondence description. Enlarge $V$ as necessary. We claim $\Phi$ takes every input there to $\mathcal L$.

\paragraph{Fixed evaluation bundles.}
For $P(D)$ first retain every leg over $U^{n+l}$. Over the disjoint locus in $W_A^{n+l}$ use \eqref{eq:7}, which follows for the plain formula by frame pushforward alone. By Lemmas~\ref{pole} and \ref{rel} the transform is in one normalized degree. Use the transform of the $R_A$-action on $P(D)$ throughout. Proposition~\ref{induced} identifies this action on the disjoint open. It commutes with the permutation maps by functoriality. Apply the same reasoning to each singleton $T_i$.

\emph{Independence from the strengthening.} Even if only the underlying version of \eqref{eq:3} is used, the following proof works unchanged. In the preceding nonzero-average argument transport the action from the right across the extended isomorphism. Here transport the polynomial generators from the right of \eqref{eq:7} on the disjoint open, then extend them by Lemma~\ref{pole}. Their relations and commutation with permutations extend by uniqueness. The maps are in the normalized heart, so their commuting cubes have the same finite cofiber interpretation. In this version we specialize the resulting transforms, without identifying them with transforms of specialized inputs.

At $z\in\Spec R_A$ put $P_z(D)=P(D)\otimes^L_{R_A} k(z)$, using the right-side module in \eqref{eq:7}. On the disjoint locus, cohomology of the specialized comparison consists of the corresponding external products with $\mathcal H^j(P_z(D))$, since the family is flat over the parameter ring. The specialized transformed cohomologies are relatively coherent by noetherianity. If $P_z(D)=0$ all vanish by Lemma~\ref{pole}. Otherwise take a chart with a nonzero cohomology and apply Lemma~\ref{force} to each singleton. Each $(T_i)_{a_z}$ then extends as a nonsingular connection across $T$. The faithful sum extends the $G$-system. Indeed all horizontal defining tensors extend uniquely by Lemma~\ref{pole} for a point chart. Their relations and inverse maps extend by uniqueness, or one can extend the tensor functor on the semisimple representation category by taking tensor summands. Call the extended system $c$. Regular singularity at $S$ follows from membership in the oper space.

Extend the cohomology isomorphisms for the entire word by Lemma~\ref{pole}, including permutations. They descend from charts by uniqueness. Apply integration, projector and costalk to the finite Postnikov filtration. Each resulting layer is, up to shift,
\[
       Q'^!\mathcal H^j(P_z(D))\otimes\Sym^n L_c\otimes D_c .
\]
All belong to $\mathcal L$ by \eqref{eq:8}. The operations commute with each finite Koszul specialization. In particular the last $l$ legs can be moved past integration of the first $n$. With total modifications retained the two descriptions are the same iterated fiber product, since the leg spaces are independent. The projections integrating the first legs are schematic quasi-compact, so base change for exceptional pullback and the projection formula apply by \cite[\S7.6, immediately before Remark 7.6.6, and 7.7.5(i)]{DG}. The same calculation passes the evaluation at the final bundle through that integration. It is essential here to use ordinary de Rham image throughout, with the shifts specified above. Their output has countable cohomology on $X$ by the same bounded transfer calculation used above. Thus Lemma~\ref{count} proves the claim on each $P(D)$.

\paragraph{Generation.}
Allow $q$ auxiliary points to vary in $C^q$ as ordinary algebraic parameters. Take the relative induction of the corresponding tensor product of evaluation bundles with an additional vector bundle from the parameter space. Extend $\Phi$ linearly in these parameters, with no differentiation in them. On affine parameter charts this is ordinary scalar extension of a continuous functor and commutes with derived fibers. At colliding auxiliary points tensor the representations before decomposing. At $S$ the frames give constant fibers. Every closed parameter fiber is therefore covered by the preceding proof. For countability, fix the final bundle point. The full bounded chain over it and the leg parameters is of finite type. The initial induction pulls back using a finite smooth atlas and transfer complexes with countable coordinate modules, since the inducing bundle is finite over the parameter charts and the operator filtration is countable. Finite affine covers on the chain, finite de Rham complexes, and taking summands preserve this bound. The auxiliary affine parameter is retained throughout. Lemma~\ref{count} followed by a finite affine Čech computation on the separated $C^q$ shows that applying $\Phi$ to the integrated generators gives objects in $\mathcal L$. This step avoids inferring generation from point insertions alone.

For details of generation, take a faithful $H$-module and its associated bundle $\mathcal F$ on $C$. Enlarge the open to the inverse image of the locus where $\mathcal F(m)$ is globally generated with $H^1=0$ and fixed $h^0$, for a common ample twist. Frame its sections, giving the usual open of a Quot scheme on the vector-bundle side. Adding an $H$-reduction is affine. Indeed $\mathrm{GL}/H$ embeds equivariantly as a closed subscheme of a representation. Sections of the associated vector bundle on $C$ are represented locally by the kernel of a map of finite vector bundles by proper curve cohomology, and the defining polynomial equations cut out a closed subscheme. Adding full frames at $S$ is affine as well. The pullback of a Plücker ample line is ample upstairs. It is a determinant of sections of $\mathcal F(k)$ for $k$ sufficiently large, up to a frame character.

On the quotient by the section frame group all powers of this line tensored by finite-dimensional representations generate quasi-coherent complexes. Indeed the ample powers detect vanishing upstairs, and tensoring by every irreducible before taking invariants detects rational representations of the reductive frame group. These are compact tests on the quotient, by finite affine covers upstairs and exactness of invariants. All finite-dimensional frame representations are retracts of finite sums of mixed tensor powers of the standard one. The Pl\"ucker character and its inverse are available in this way as well. By Künneth and relative Serre duality these tests are built from the integrated generators just treated, including duals and determinants. Explicitly, for the curve projection $p$ a sections bundle $Rp_*\mathcal F(k)$ has dual $Rp_*(\mathcal F^\vee(-k)\otimes K_C)[1]$. A mixed word is computed on a power of $C$ by exterior products of the indicated factors over the bundle stack. Alternating idempotents supply determinants. Induction commutes with this parameter integration on a chart by the finite affine \v Cech calculation and tensoring with the transfer module. Thus one uses exactly the evaluation bundles with parameter twists allowed above. Induction generates the twisted D-category by adjunction and conservativity of the underlying sheaf on smooth charts. Left induction commutes with restriction to opens. The preimage of $\mathcal L$ under $\Phi$ is localizing, so the claim follows.

Finally $\Phi(N)$ is a nonzero geometric holonomic complex on the smooth affine $X$. It is compact, hence in the thick span of the compact generators $D_c$ of $\mathcal L$. The long cohomology sequence and passage to summands show that some $D_c$ is geometric. Restricting the other variables to points recovers each label of this same $c$, with nonzero constant multiplicity. This simultaneous step matters in type $D_4$. The faithful sum tensor-generates, and finite character twists and pinned automorphisms preserve the resulting conclusion for $e$.
\end{proof}

\section{Passage to quasi-projective varieties}\label{varieties}
\begin{cor}[Dense-open conclusion]\label{ls}
On any smooth connected quasi-projective complex variety $Z$, a nonzero semisimple local system $S_0$ is of geometric origin if and only if $\End S_0$ is of geometric origin and $\det S_0$ has finite order. This implies the tensor-factor question after \cite[Proposition 2.10]{LS}.
\end{cor}
\begin{proof}
The necessary direction follows by tensor closure and Deligne's connected-monodromy theorem \cite[Corollary 4.2.9(a)]{Del} on a common witness open. For the converse on a curve remove enough points and pass to a connected cover whose smooth compactification has genus at least two. For example take a double cover using a section of a sufficiently positive squared line bundle with simple zeros and delete its branch locus. We can pass to further finite étale covers of the remaining open and descend geometric origin by \cite[Proposition 2.10]{LS}.

Kill the component group of the algebraic monodromy of $S_0$. The connected closure is reductive by semisimplicity. Its image on endomorphisms is semisimple by Deligne on a witness for $\End S_0$. The kernel consists of scalars and is finite by the determinant, hence the closure is semisimple. The fundamental group of the open curve is free, so lift to the product of simple simply connected factors. The image is dense by finiteness and dimension. Each simple Lie ideal now gives a geometric adjoint subsystem of $\End S_0$. For centerless factors this faithful representation suffices. For every other factor apply Theorem~\ref{extract}, shrinking separately for the generic opers. On a common open all representations of the product are geometric, giving $S_0$ after descent.

For higher dimension we recall the needed extension of \cite[Lemma 6]{L}. Take a smooth compactification with normal crossings boundary, and sufficiently ample general complete-intersection curves through an interior point $x$, transverse to the boundary and avoiding its multiple intersections. Equivalently use very ample sections on the blowup at $x$ of class $kL-E_x$, with $L$ ample downstairs. The open curves surject on $\pi_1(Z)$ by quasi-projective Lefschetz \cite{HL} applied successively, followed by blowdown. Blowdown induces a surjection since the complement of $x$ already does. The strict transforms meet the exceptional divisor in one point, providing the marked section. We apply the curve conclusion to the restriction of the entire system. Its restriction is semisimple by surjectivity. Geometric origin of the endomorphisms restricts by taking general curves meeting a common witness open.

Here are details for descending a simple constituent $D$ from this family. Choose a parameter generic over a countable algebraically closed field of definition of the family, avoiding exceptional loci. Choose a smooth projective cohomological witness on a smaller open curve which also omits $x$. Spread the witness, its morphism and all deleted points over a smooth integral parameter $T'$ dominant over the original curve parameter space. Indeed the finitely many coefficients and ordered points generate a finite type field extension of the field of definition, including the chosen generic parameter. Take a model and shrink so the curves are smooth proper with disjoint marked sections and the witness smooth projective over their complement. This keeps the original complex realization of the generic point. Let $q:Y^\circ\to T'$ be that complement and $u$ its evaluation into $Z$. The universal evaluation remains dominant by the incidence description of the ample linear systems.

The image $\Pi$ of the fiber fundamental group is normal with quotient $\pi_1(T')$ by local triviality of smooth proper pointed curves with the marked sections removed. It maps onto $\pi_1(Z)$. Put $D'=u^*D$ and let $H_0$ be the witness cohomology. The system $D'|_\Pi$ is simple. By semisimplicity on the selected punctured fiber,
$P=\Hom_\Pi(H_0,D')$ is nonzero and is a local system on $T'$. Evaluation surjects from $H_0\otimes q^*P$ onto $D'$. Fill only the $x$-section via $j:Y^\circ\to Y^+$, and write $s$ for this section. Then $D'$ extends there and the inclusion of the multiplicity space gives
\[
                    P\hookrightarrow s^*j_*H_0^\vee\otimes D_x .
\]
In particular the boundary points have stayed deleted. The right side has geometric simple factors on a dense open by six operations, or by resolving a proper compactification and applying invariant cycles at the section as in \cite[Lemma 6]{L}. Shrink $T'$ now. Because the fiber still surjects, $D'$ remains simple. The injection follows by applying $s^*j_*$ to $q^*P\subset H_0^\vee\otimes D^\prime$, since the parameter pullback has trivial monodromy around the filled section and punctured transverse disks are connected. A first nonzero evaluation in a composition series of $P$ exhibits $D'$ as a quotient of the tensor with a geometric simple subquotient pulled back from $T'$. Take a generically finite multisection of the dominant evaluation map, shrinking the target to make it finite étale. Finite-cover descent gives geometric origin of $D$. Dimension zero is immediate for local systems.

For two nonzero semisimple systems of finite determinant each endomorphism system splits off the endomorphism system of their tensor by normalized partial trace. For a tensor power, finiteness of the determinant follows from $\det(S_0^{\otimes m})=(\det S_0)^{m(\operatorname{rk} S_0)^{m-1}}$. \end{proof}

\begin{cor}[Central isogenies]\label{isog}
Let $f:H'\to H$ be a central isogeny of connected complex reductive groups. Let $\rho$ be a representation of the fundamental group of a smooth connected quasi-projective complex variety into $H$, semisimple of geometric origin in one faithful algebraic representation. For every existing lift $\rho'$ through $f$, and every algebraic representation $T$ of $H'$, the system $T\rho'$ is semisimple of geometric origin.
\end{cor}
\begin{proof}
The image closure downstairs is reductive by faithfulness and semisimplicity. The closure upstairs maps onto it with finite kernel, so its unipotent radical is trivial. Complete reducibility in characteristic zero also handles the finite component group. Take $T$ irreducible as an $H'$-module. If $e$ is the exponent of $\ker f$, Schur's lemma descends $\End T$ and $(\det T)^e$ to $H$. A faithful representation and its dual tensor-generate, so the first gives a geometric system. The second gives a geometric character, of finite order by \cite[Corollary 4.2.9(a)]{Del} on a witness open. Hence $\det(T\rho')$ has finite order. Apply Corollary~\ref{ls} to the entire $T\rho'$, which may be reducible. Take direct sums. For curves this uses only the curve part of that corollary.
\end{proof}

\noindent
For a central torus the unrestricted existing-lift assertion fails already for an infinite-order character over the trivial group. The motivic application \cite[\S3]{ML} prescribes the torus parameter from the distinguished fiber before applying the finite-kernel result.
\section{Relation to earlier work and scope}
\paragraph{What would falsify the reduction.}
A fiberwise isomorphism indexed by $x\in W_A(\C)$ allows arbitrary rank-one twists along $W_A$. It cannot replace the horizontal isomorphism. A single-component version of \eqref{eq:3} would be false for a label changing topological degree. At extra marks the family of opers in \eqref{eq:1} need not have trivial monodromy. Lemma~\ref{force} uses only those fibers for which the induced multiplicity complex survives. Nor can one assume perfect relative cohomology for arbitrary exponents. For example the operator $t\partial_t-\lambda$ on $\C[\lambda,t,t^{-1}]$ has cokernel $\bigoplus_{j\in\mathbb Z}\C[\lambda]/(\lambda-j)$. The proof specializes by finite Koszul complexes before computing ranks. A nonzero central quotient by itself proves no Hecke property. The operator action in Proposition~\ref{ward} and the action on the localized moving vacuum must coincide.

\paragraph{Sources of the individual ingredients.}
Zhu \cite[(2.5)--(2.6), Theorem 8, Remark 2.1 and Corollary 9]{Z} already gives a coefficient-linear moving formula, the use of an extra point, and specialization for a simply connected generic automorphic group. We use an adjoint automorphic group, retain its nonneutral components and verify nonvanishing at full frame level. We claim no priority for the extra-point method or the principle of linearity. The centered action on the full-level local vacuum already has the regular-singular bound by \cite[Theorem 5.6(1)]{FFT}, also \cite[Theorem 4]{CK} at depth zero. BD stated a stronger full-level global image formula in \S3.8.2. Thus even the image conclusion of the pole calculation has a prior statement. The symbol method is classical BD, and flatness arguments at other levels occur in \cite{Z,KXY}. The flagged nilpotent dimension calculation belongs to the theory of parahoric Hitchin systems \cite{BKS}.

F{\ae}rgeman \cite[Theorem 1.4.1.1, \S\S1.4.2--3,4.5--6]{F} gives a different nonvanishing argument via Whittaker coefficients, and explicitly discusses the issue for general residues. In \S4.5.19 he separates interior linearity from the compatibility at a marked point. The corresponding unmarked comparison in \cite[v3, Theorem 15.1.7 and Corollary 15.5.9]{II} has target on ordinary bundles. His existence statement precludes claiming a new general existence principle on the basis of the present calculation. The 2026 multi-marked tame work \cite{OAI} has a positive-characteristic target. The symmetric-power cutoff and the final moving test have precedents in \cite{FN,F,L}. The projective tensor-factor proposal is \cite{L}. The companion manuscript \cite{ML} gives another account of its unramified moving action. The determinant argument for a residual line and the tests on a family of curves overlap with that account. Neither the full-level comparison nor the present extraction uses the motivic transfer theorem there. The result on privileged $\mathrm{SL}_3$ systems in \cite{MW} has different hypotheses. The reduction here uses full frames, a one-sided global pole argument, and a dimension computation for the unrestricted specialization. We found no earlier proof of the whole quasi-projective implication in the sources checked. This is a limited bibliographic finding.

\paragraph{Transport and related work.}
The smooth finite-dimensional direct-image argument, loose resolutions, ind-scheme statement and equivariant Hecke assertion are in \cite[\S\S7.2.10,7.3.7--11,7.11.14--18,7.14.10]{BD}. The local formal coordinates and symbol calculus used here are also theirs. Raskin \cite[\S1.4.25]{Top} describes a strongly loop-equivariant construction by duality and passage to spherical invariants. Arinkin et al.\ \cite[Theorem-Construction 15.1.7, Remark 15.1.8 and \S\S15--16]{II} give critical localization with Hecke compatibility and higher coherence in their setting. For related work on global Langlands over function fields see Liu \cite{Liu}. We use no result from that manuscript. These precedents preclude claiming the localization principle itself. The localization assertion has a direct antecedent in \cite[Proposition 7.14.10]{BD}. The family argument in \S7.14.3, the differential in \S7.14.5 and the projection assertion in \S7.11.16 there have proof details left to the reader. The contraction exponential is the classical Kalkman operator, up to conventions \cite{AM}. We propose a verification on bounded kernels with arbitrary old frames and a specific use of this statement in extraction. We claim no priority for the Hecke-module principle, the exponential, or the vacuum theorem. For a nonzero nilpotent $N$ one has $\exp(kN)\ne1$ for every positive integer $k$, by the finite logarithm. Thus the unipotent case requires a separate treatment.

\paragraph{Change of ambient space.}
Saito \cite{Sai,Sai2} develops induction, differential complexes and direct image, and the theory on singular analytic spaces. Beilinson and Drinfeld \cite[\S7.11.6, pp.\ 305--306]{BD} explicitly give independence of the ambient for finite type closed support in a formally smooth ind-scheme, mentioning the Schubert example. We claim no priority for that equivalence. Lemma~\ref{two} records how the comparison on induced terms interacts with transfer, changes of lift and smooth frame charts in the application here.
The finite smooth direct image already appears in \cite[\S7.2.10]{BD}, and the finite singular embedding and right crystal formalism in \cite[\S\S2.5,4.2,5.5]{Cr}. The point requiring a separate argument here is functorial comparison on the formal frame charts, including change of embedding and the unbounded representative. The proof above separates the exact elimination of a graph disk from ordinary direct image along a positive-dimensional variety. Confusing these would incorrectly give exactness of direct image to a point for every smooth projective variety. Testing only a smooth orbit would also miss a possible contribution supported on its boundary. For the normalization, closed fibers alone miss a flat line, and even its underlying trivial bundle admits the connection $\mathrm d+\alpha$ for a nonzero regular form. The determinant retract and the highest weight test have different functions. The use of 1-affineness in the latter concerns the full Ran-linear assertion, not an equality of functors obtained only after integration.

\paragraph{Why we retain the direct image proof.}
A proposed alternative using formal coordinates and adjunction would require twisted strong equivariance of global sections for loops extended by coordinate changes with nilpotent translations. The outline in \cite[\S\S1.4.22--25,11.3]{Top} distinguishes the colimit and limit categories on the non-quasi-compact space. The existence of a torsor does not by itself identify these functors, their twists or their values on the test objects. In addition, an action from $\End(\mathbb V)$ on a derived Hom complex has to be compared with insertion before taking coordinate invariants. We use the horizontal multiplication map above instead. Our linearity argument follows the coefficient formalism of \cite[\S\S5.4,7.9.7]{BD} and the level construction of \cite[\S2]{Z}.

\paragraph{Method and verification.}
A draft prepared with Anthropic's Claude suggested testing linearity with an auxiliary disk. The proof here uses the center on the moving disk itself. This manuscript was developed with OpenAI's ChatGPT, which generated most of the text, developed mathematical arguments, searched the literature and wrote local verification code. The proof is proposed for review. The new operator and transfer tests are recorded in \texttt{Transfer-checks.py}. In particular, the equivariant replacement of Proposition~\ref{comp}, the smooth descent in Section~\ref{ambient} and relative coherence in extraction merit independent scrutiny. The companion script \texttt{Ambient-checks.py} tests finite identities, including changes of lift at a singular vertex and Jacobian transitions. It supplies no formal verification of the categorical or global arguments.

\noindent\textbf{Author information.} Christopher D. Long,
\href{https://orcid.org/0009-0002-7614-381X}{ORCID 0009-0002-7614-381X},
\href{https://hexagonmath.org/users/user_e6a5337d-f0eb-40d3-a2e8-5c4b8666c014}{Hexagon profile}.
\begingroup\small\raggedright
\endgroup
\end{document}